\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{How many finite-time fluctuation measurements\\can certify a thermal occupation?}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small \href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{Public research manuscript, Revision 9, 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Can finite-time fluctuation measurements certify a thermal occupation, and how do the number of settings, statistical shot budget and absolute readout strength constrain the answer? We fix a positive frequency band, Lipschitz occupation perturbations, exact total energy and a norm and duration cap on real switching functions. For $m$ deterministic settings and bounded scalar error $\delta$, sharp testing and reconstruction errors in weighted $L^1$ are of order $\max\{(m+1)^{-1},\log\log(1/\delta)/\log(1/\delta)\}$. One randomized setting achieves the logarithmic testing term, whereas adaptive randomized reconstruction retains the count term. A common unknown gain and offset preserve the deterministic order; two reference-equalized randomized settings attain the calibrated testing order. For independent centered Gaussian quadrature reports with known additional white variance $\eta$, we obtain a uniform joint crossover: testing and reconstruction risks are respectively of order $\max\{N^{-1/2},b\}$ and $\max\{N^{-1/3},b\}$, where $b=\log L/L$, $L=\log(e^e N(\eta_*/\eta)^2)$ for $0<\eta\le\eta_*$, and $b=0$ at zero floor. The ideal power-law rates therefore require exponentially small floors on their respective resolution scales. At zero readout floor, an unknown norm-relative waveform error $\epsilon$ instead produces an exact alias even with unlimited shots; the sharp additional risk is $\log\log(1/\epsilon)/\log(1/\epsilon)$, with matching finite-shot bounds. For a fixed causal time-invariant convolution obeying a total-variation impulse error cap $\epsilon$ and preserving a fixed command interval, the sharp calibration floor is instead linear in $\epsilon$ for both risks, with exact energy-matched aliases even using four signed causal taps or five nonnegative normalized taps. A single unknown scalar gain can be removed by the independent energy constraint without degrading the ideal statistical orders. With an independent trusted reference preparation through the same fixed causal response, one paired-comparison bit per two shots restores both ideal shot rates uniformly even at in-band transfer zeros, without waveform recovery. Relative source-path mismatch reinstates a sharp linear floor, while absolute impulse mismatch is governed by the integrated low-transfer region: for sublevel exponent $1/k$, the improved sufficient floor is $\epsilon^{2/(k+1)}$ when $k>1$ (logarithmically corrected linear when $k=1$), and actual positive probability-tap families give sharp nonlinear floors for every even $k\ge2$. Real translated-pulse sums attain the rates, with matching physical positive energy-matched alternatives against adaptive randomized protocols. The results concern a specified band-isolated occupation channel, not general KMS states or a hardware noise guarantee.
\end{abstract}

\section{An operational thermal null}
The fluctuation--dissipation relation ties equilibrium fluctuations to response \cite{Kubo}. It does not imply the converse from finitely many integrated fluctuation measurements. Analytic continuation from truncated Fourier data is already known to be ill-conditioned \cite{LS,IN}. Our question concerns an actual restriction on the measurement: only a nonnegative quadratic spectral filter from a real, finite-duration switch is available per setting, with fixed energy to prevent arbitrary amplification. We determine the joint price of a finite number of such settings and absolute errors, keeping positivity and the energy constraint in the difficult alternatives.

Let \(I=[\omega_0,\omega_1]\subset(0,\infty)\) and \(T>0\) be fixed, and write \(n_\beta\) for the known Bose occupation at \(\beta>0\). The class consists of \(n=n_\beta+f\) where \(f\) vanishes off \(I\), is globally Lipschitz with constant at most a fixed \(L_f>0\), obeys a fixed positive sup cap, and \(n>0\) on the band. The rest of the spectrum is known. The total energy datum requires \(\int_I e(\omega) f(\omega)\,d\omega=0\), with a known continuous weight \(e\) bounded above and away from zero on \(I\). We assess \(f\) in \(L^1(e\,d\omega)\). In the calibrated model a switch \(s\in C_c^\infty((0,T);\R)\), \(\norm{s}_{2}\le1\), reports
\begin{equation}
Y_s(f)=\int_I g(\omega) f(\omega)\abs{\widehat s(\omega)}^2\,d\omega,\qquad
\widehat s(\omega)=\int_0^T s(t)e^{i\omega t}\,dt ,
\label{measure}
\end{equation}
up to absolute error \(\delta\). The known coupling density \(g\) is continuous and bounded above and away from zero on \(I\). Equation \eqref{measure} describes a calibrated linear bosonic occupation readout after subtracting the known reference and vacuum contributions. It is the definition of the observation model here, not a claim about every instrument that measures fluctuation--dissipation balance.

For example, if an instrument integrated the entire band against \(e\), exact agreement of that reading would say only that the net energy perturbation vanishes. Two smooth bumps of opposite sign with matched weighted integrals can change the occupation while leaving that datum unchanged. In particular, the energy stored in the complement of the filter supports is not, by itself, a bound on the amount of undetectable change. The result below quantifies this problem for the physical class \eqref{measure}.

\section{Sharp decision and reconstruction radii}
For deterministic testing, success means distinguishing \(f=0\) from every allowed \(f\) with \(\norm{f}_{L^1(e)}\ge r\), for every allowed error vector. For reconstruction, the loss is the worst-case error of an estimated \(f\) in the same norm. We allow deterministic history-dependent setting selection in the lower bound and use a nonadaptive upper bound. Let \(L=\log(1/\delta)\) for \(\delta>0\), and define \(\rho(0)=0\), \(\rho(\delta)=\log L/L\) for \(0<\delta<e^{-e}\).
\begin{theorem}
For sufficiently small \(\delta\) and any \(m\ge1\), both the optimal deterministic separation radius for testing and the optimal deterministic worst-case reconstruction error in \eqref{measure} have order
\begin{equation}
 R_{m,\delta}=\max\{(m+1)^{-1},\rho(\delta)\}.
\label{rate}
\end{equation}
The constants depend only on the fixed model parameters. For the noise part of the lower bound, even the entire collection of admissible switches cannot distinguish the constructed alternative at error \(\delta\).
\end{theorem}

\subsection{Positive alternatives in a finite setting kernel}
In a fixed subinterval interior to \(I\), put \(N\) disjoint translates of a nonnegative smooth rescaled bump in intervals of length comparable to \(N^{-1}\). Each has height comparable to \(c/N\), energy-weighted integral comparable to \(c/N^2\), and first derivative bounded by a fixed constant times \(c\). Choose the common \(c>0\) small enough for the prior; any linear combination with coefficients in \([-1,1]\) is admissible apart from the energy equation, which will be imposed exactly. Its negative part cannot overcome the positive infimum of \(n_\beta\) on this subinterval.

Impose \(r\) homogeneous linear equations on these coefficients, and take \(N=2r+2\). An extreme point of the kernel intersected with the coefficient cube has at least \(N-r\) saturated coordinates: otherwise there is a nonzero kernel direction supported on the free coordinates, and a short segment through that point remains in the cube. Disjoint support gives an \(L^1(e)\) distance at least \(c'/N\), while every imposed equation holds exactly. Apply this with the \(m\) settings on the exact reference transcript plus the energy equation. Every response of the constructed alternative then agrees with the reference, including under deterministic adaptive choice on that transcript. Thus neither decision nor reconstruction can have a smaller setting term in \eqref{rate}. The same indistinguishable pair gives half its separation as a reconstruction lower bound.

\subsection{One noise witness against every allowed switch}
Use the same construction with the energy equation and the \(n\) equations \(\int_I g f\,\omega^j\,d\omega=0\) for \(0\le j<n\). This gives distance at least \(c/n\). For any allowed \(s\),
\[
\abs{\widehat s(\omega)}^2=\int_0^T\!\int_0^T
 s(t)s(u)e^{i\omega(t-u)}\,dt\,du .
\]
On \(I\), truncating the exponential at degree \(n-1\) has remainder at most \(e^{T\omega_1}(T\omega_1)^n/n!\), uniformly in both times. The integrated absolute weight is at most \(T\) by the energy cap. By the imposed cancellations,
\[
 \sup_s \abs{Y_s(f)}\le C(C_0/n)^n .
\]
For \(n\) a sufficiently large fixed multiple of \(L/\log L\), this is at most \(\delta\). The exact reference transcript is then compatible with the same alternative for every allowed switch. This proves the second lower bound in \eqref{rate} and explains why adding settings alone cannot beat it.

\subsection{Physical translated pulses attain the same rate}
Choose a nonnegative real smooth pulse \(p\) of unit \(L^2\) norm and short support strictly inside \((0,T)\). It can have \(\inf_I\abs{\widehat p}>0\): after an irrelevant common phase, take the support short enough that the phase variation is less than \(\pi/2\) on \(I\). Fix \(T_0>0\) with \(T_0\omega_1<\pi/2\) so every translate \(p_t(u)=p(u-t)\) for \(0\le t\le T_0\) remains inside the duration window. Put \(s_t=(p+p_t)/\sqrt{N_t}\), \(N_t=\norm{p+p_t}_2^2\in[2,4]\). One reading of \(Y_p\) and one of \(Y_{s_t}\) give a reading of
\begin{equation}
 C(t)=(N_t/2)Y_{s_t}-Y_p
   =\int_I w(\omega) f(\omega)\cos(\omega t)\,d\omega,
 \qquad w=g\abs{\widehat p}^2 ,
\label{readout}
\end{equation}
with error at most \(3\delta\). The formula holds for overlapping pulses and uses only real switches. The uniform amplitude and first derivative bounds of this family can be reduced by one common fixed factor, at a fixed sensitivity cost, if positive amplitude or slew caps are imposed. It does not require shorter pulses as \(m\) grows.

For \(n+1\le m\) use the reference \(C(0)\) and \(t_j=j\Delta\), \(\Delta=T_0/n\), \(j=1,\ldots,n\). For two admissible occupations consistent with the data, let \(F\) denote their difference; its \(n+1\) moments in \eqref{readout} are \(O(\delta)\). Affinely rescale \(z=\cos(\Delta\omega)\) on \(I\) to \(x=A_\Delta z+B_\Delta\in[-1,1]\). The derivative \(dx/d\omega\) is bounded above and bounded away from zero in absolute value uniformly in \(n\): the length of the \(z\) interval is comparable to \(\Delta^2\), and \(\omega\ge\omega_0>0\). Also \(\abs{A_\Delta}+\abs{B_\Delta}\le C n^2\). By the classical Jackson approximation bound \cite{Jackson}, a degree-\(n\) polynomial \(P\) approximates \(F(\omega(x))\) uniformly by \(C/n\) and has bounded sup norm on \([-1,1]\).

In \(z\) put \(Q=P(A_\Delta z+B_\Delta)\). Expanding \(P\) in Chebyshev polynomials, its coefficients are at most twice its sup norm; on \(-1\le z\le1\), \(\abs{T_j(A_\Delta z+B_\Delta)}\le (1+2\abs{A_\Delta z+B_\Delta})^j\). Thus the sum of the absolute Chebyshev coefficients of \(Q\) on \([-1,1]\) is at most \((C_1 n)^{C_2 n}\) for \(n\ge2\). Since \(T_j(z)=\cos(j\Delta\omega)\), these coefficients multiply precisely the physical moment readings. With \(w\) bounded above and below,
\[
 \norm{F}_{L^1(w)}^2
 \le C\int_I w F^2
 \le \frac{C}{n}\norm{F}_{L^1(w)}+C\delta(C_1 n)^{C_2 n}.
\]
Use \(n\le m-1\) and, for nonzero noise, \(n\) no larger than a sufficiently small constant multiple of \(L/\log L\); take the largest admissible such order. The last term is then \(O(n^{-2})\), and the diameter of the feasible class is \(O(R_{m,\delta})\). For small bounded \(m\), a fixed trivial diameter bound suffices. Choose any admissible fit; a true occupation guarantees the feasible set is nonempty. This gives reconstruction, and thresholding the fitted distance from the reference gives the testing upper bound. The proof uses no complex-valued readout or samples of the occupation itself.

\section{A common unknown gain and offset}
The calibrated part allowed known out-of-band contributions to be removed. For a separate calibration statement suppose instead that the detector channel physically couples only to \(I\), and the reported raw value is
\[
 Z_s=b+a\int_I g(\omega)(n_\beta(\omega)+f(\omega)+v(\omega))
                           \abs{\widehat s(\omega)}^2\,d\omega .
\]
Here \(v\ge0\) is a known Lipschitz vacuum/background term, \(a\in[a_-,a_+]\) with \(a_->0\) is a common gain, and \(b\) is a common offset. The additive deterministic errors still apply to these raw values. The true total occupation energy in the band is independently known exactly, so \(\int e f=0\) as before. The choice of physical band coupling is a premise of this statement, not a sharp-frequency claim about time-limited switching.

\begin{proposition}
In this unknown-calibration variant the sharp order \eqref{rate} is unchanged, with at most one additional reference switch. The common gain can be recovered with error of the same order.
\end{proposition}
Use \(s=0\) to measure \(b\) within \(\delta\). If the zero setting is not admissible but amplitude scaling is, use \(p\) and \(p/2\) and eliminate the quadratic signal; the error cost is constant. For two triples fitting the data, the difference of their offsets is \(O(\delta)\), and after offset correction the difference of effective densities is
\[
 F=a_1(n_\beta+f_1+v)-a_2(n_\beta+f_2+v).
\]
It is uniformly bounded and Lipschitz on \(I\), so the preceding moment, polynomial and weighted diameter argument applies to \(F\) without needing it to vanish at the endpoints. It gives \(\norm{F}_{L^1(e)}=O(R_{m,\delta})\). The energy datum implies
\[
 \int_I e F=(a_1-a_2)\int_I e(n_\beta+v).
\]
The second factor is strictly positive and known. Hence the gain difference is controlled and, since \(a_->0\) and the occupations are uniformly bounded, the occupation difference has the same order. One additional reference does not change the order even for bounded \(m\), when a constant upper bound suffices. For the lower bound restrict both hypotheses to any one common admissible gain and offset. This also shows why the conclusion uses \emph{shared} calibration and an independent energy datum. It does not assume freely varying gains across settings or unknown spectral tails can be calibrated by this trick.

\section{Randomized null testing with one switch}
The quantifier order in Theorem 1 is essential. We now fix the unknown occupation \emph{before} drawing a private random setting, allow its bounded additive error to depend on the realized setting, and require worst-case false-negative probability at most a fixed \(\alpha\in(0,1/2)\). The level under the null is zero for the tests below. This is randomized hypothesis testing, not simultaneous success for all occupations on each seed. We retain the same physical switches, prior, band, time and energy constraints.

\begin{theorem}[One-switch randomized decision]
For every fixed \(\alpha\in(0,1/2)\), the optimal randomized separation radius in \eqref{measure} at fixed duration, with even one scalar switch, is of order \(\rho(\delta)\) as \(\delta\downarrow0\). This lower bound applies even to arbitrarily many adaptive randomized switches. For exact data one continuously randomized switch detects every fixed nonzero admissible occupation perturbation with probability one.
\end{theorem}

\paragraph{Small-set propagation.}
For a real polynomial \(P\) of degree at most \(N\), bounded by \(u\) on a subset \(E\subset[0,T_0]\) of measure at least \(\alpha T_0\), one has
\begin{equation}
\sup_{[0,T_0]}|P|\le u(C/\alpha)^N \quad (N\ge1).
\label{eq:remez}
\end{equation}
For completeness take \(N+1\) nodes in the closure of \(E\) spaced by at least \(h=\alpha T_0/[2(N+1)]\), using equal-measure quantiles. The existence of the nodes follows since the distribution function of Lebesgue measure restricted to \(E\) is 1-Lipschitz. The Lagrange denominator for node \(j\) has modulus at least \(h^Nj!(N-j)!\); the numerator is at most \(T_0^N\). Summing yields \(u(2T_0/h)^N/N!\), bounded as in \eqref{eq:remez}. The degree-zero case is immediate.

For any uniformly bounded Lipschitz \(h_0'\) on \(I\), write \(C_{h_0'}(t)=\int_I w h_0'\cos(\omega t)\). The stability argument of Section 2.3 with all grid readings bounded by \(\eta\) gives
\begin{equation}
 \sup_{0\le t\le T_0}|C_{h_0'}(t)|\le\eta
 \quad\Longrightarrow\quad
 \|h_0'\|_{L^1(e)}\le C\rho(\eta).
\label{eq:cos-stability}
\end{equation}
Indeed use \(n\) a sufficiently small fixed multiple of \(\log(1/\eta)/\log\log(1/\eta)\) in that proof. The weights are equivalent and the proof uses only the bounded Lipschitz prior on the difference; no endpoint or energy constraint is needed in \eqref{eq:cos-stability}.

\paragraph{Calibrated physical test.}
Use Section 2.3's real normalized translated sums, only now take a single \(t\) uniformly from \([0,T_0]\). Write
\[
 H_f(t)= C_f(0)+C_f(t),\qquad
 Y_{s_t}(f)=2H_f(t)/N_t.
\]
No separate reference pulse reading is necessary: the reference-subtracted scalar model \eqref{measure} has known zero under the null. Reject if the absolute observed value exceeds \(\delta\). Under the null this never rejects. Failure under the alternative requires \(|Y_{s_t}|\le2\delta\), hence \(|H_f(t)|\le4\delta\). Suppose the latter sublevel set has length at least \(\alpha T_0\). Taylor approximation on the full interval by a polynomial of degree \(N=\lceil 3L/\log L\rceil\), \(L=\log(1/\delta)\), has uniform remainder \(C(C_0/N)^N\le\delta^2\) for sufficiently small \(\delta\), since frequencies and prior are bounded. Applying \eqref{eq:remez} to this polynomial yields
\[
 \|H_f\|_\infty\le 5\delta(C/\alpha)^N+\delta^2\le\delta^{1/2}
\]
for fixed \(\alpha\) and sufficiently large \(L\). Since \(C_f(t)=H_f(t)-H_f(0)/2\), Eq.~\eqref{eq:cos-stability} gives \(\|f\|_{L^1(e)}\le C_\alpha\rho(\delta)\). Contraposition proves uniform success at a sufficiently large constant times the noise floor. The exact same simultaneous moment-cancelled alternative of Section 2.2 is consistent with all null readings, regardless of the seed or history, so proves the matching randomized lower bound. At zero noise, \(H_f\equiv0\) implies \(C_f\equiv0\) on the interval, hence everywhere by analyticity. Uniqueness of the Fourier transform of the even extension of \(wf\) and positivity of \(w\) imply \(f=0\). A nontrivial real analytic function has a zero set of measure zero. This proves the theorem, with no finite setting-count term in this randomized decision problem.

\paragraph{Finite randomized menus.}
For \(\delta>0\), continuous timing randomness is unnecessary. Choose an evenly spaced grid of \(M\) delays on \([0,T_0]\), where \(M\ge 4(N+1)/\alpha\) and \(N=\lceil3L/\log L\rceil\) as above. If at least \(\alpha M\) grid points lie in the bad sublevel set, select \(N+1\) among their ordered indices at successive rank gaps at least \(\lfloor(\alpha M-1)/N\rfloor\); their delay separation is at least a constant times \(\alpha T_0/N\). The same Lagrange bound gives the same contradiction. Thus a single uniformly drawn element of a precomputed menu of order \(L/\log L\) gives the same decision radius. Conversely any fixed menu of \(M\) arbitrary legal settings has an exact common measurement kernel with physical positive energy-matched alternatives at distance \(c/(M+1)\), by Section 2.1. Random sampling within that finite menu cannot evade this obstruction. To certify at a constant multiple of the noise floor the menu's cardinality must therefore scale at least as \(L/\log L\); the number of actually used settings can nevertheless be one. This finite-menu result also applies to the random delay in the paired calibration test below. At \(\delta=0\) the finite-menu cardinality is not fixed: the almost-sure exact test uses continuous randomness.

\section{Two switches with unknown common gain and offset}
The common affine calibration model of Section 3 also admits a randomized test at the same noise floor using just two legal settings, without separately estimating either nuisance. Let \(h_0=n_\beta+v\) and \(A=C_{h_0}(0)>0\); the known reference expectation before offset and gain for \(s_t\) is \(A_t=2(A+C_{h_0}(t))/N_t\), uniformly positive since \(T_0\omega_1<\pi/2\). Pick a constant \(B_*>0\) no larger than \(\min(A,\inf A_t)\). Use the same two actual switch shapes but scale their amplitudes: \(p\sqrt{B_*/A}\) and \(s_t\sqrt{B_*/A_t}\). Each meets the cap, and each has reference expectation exactly \(B_*\). The difference of their observed raw readings is zero under the null, apart from an error bounded by \(2\delta\). Under the alternative its exact value (random pulse minus reference) is
\begin{align}
 D_f(t)&=aB_*\left[\frac{C_f(0)+C_f(t)}{A+C_{h_0}(t)}
                   -\frac{C_f(0)}{A}\right]\
 &=\frac{aB_*}{A(A+C_{h_0}(t))} C_{h}(t),\
 h&= A f-C_f(0)h_0 .
\end{align}
The prefactor is uniformly bounded above and below by positive constants, and \(h\) is uniformly bounded and Lipschitz. The exact energy datum gives
\[
 \int_I e h=-C_f(0)\int_I e h_0,\qquad
 A\|f\|_{L^1(e)}\le 2\|h\|_{L^1(e)}.
\]
Consequently the same Taylor and polynomial argument, applied directly to \(C_h\), shows that rejecting when the absolute observed difference exceeds \(2\delta\) has uniform false-negative probability at most \(\alpha\) above a constant times \(\rho(\delta)\). At exact data it detects every fixed nonzero admissible \(f\) almost surely. The all-settings lower bound is unchanged by restricting both hypotheses to a common fixed allowed gain and offset. The construction needs neither a zero switch nor separate calibration of \(a\) and \(b\), but requires an absolute known reference spectral shape, common calibration across the two readings, and the energy datum (which excludes proportional occupation changes that alias gain).

If the offset \(b\) is unrestricted real, one switch is insufficient for any nontrivial uniform test in this raw model, even at exact precision. Fix any allowed alternative and common gain. Mix both its offset and the null offset with the uniform law on \([-B,B]\), independently of the setting seed. Conditional on any chosen one switch, the two readings have uniform laws translated by at most \(a_+T\|gf\|_1\). Their total variation is bounded by \(a_+T\|gf\|_1/(2B)\), uniformly for the joint data including the seed. Let \(B\to\infty\); a test with uniform error below one half would contradict the vanishing total variation. This is a prior over fixed allowed offsets, not an offset chosen after seeing random settings. No such minimality conclusion is asserted for independently bounded offsets.

\section{Randomized reconstruction: the count--precision boundary is unchanged}
The preceding one-setting decision has no counterpart in general reconstruction. Define the randomized reconstruction risk as the infimum, over measurable strategies using at most $m$ scalar readings, of the worst-case expected loss $\mathbb E\|\widehat f-f\|_{L^1(e)}$. The supremum is over admissible fixed occupations and admissible bounded errors, which may depend on the seed and history. The random seed is independent of the input.
\begin{theorem}[Sharp randomized adaptive reconstruction]
In the calibrated model \eqref{measure}, and in its shared affine-calibration variant of Section 3, the optimal randomized reconstruction risk has order $R_{m,\delta}$ of \eqref{rate}, for every $m\ge1$ and sufficiently small $\delta\ge0$. In particular even at exact precision no adaptive randomized policy can improve the inverse-linear setting cost. The setting lower bound holds even if arbitrary scalar linear functionals of the occupation perturbation are allowed at no extra cost.
\end{theorem}
The deterministic upper bound already proved is admissible for randomized strategies. Measurable approximate fitting can be used: take a countable dense subset in the uniform topology of the fixed bounded Lipschitz class (and bounded gain interval after reference subtraction), and use the first fit within twice the tolerance. At zero tolerance the nonadaptive continuous measurement map on the compact closed class admits a Borel choice of a compatible fit; one may include nonnegative occupations in the closed class, since all estimates continue to hold there. The all-settings moment witness of Section 2.2 supplies the same noise lower bound even with a private seed: choose the two fixed inputs $f=0$ and the moment-cancelled alternative, and select bounded errors that make their transcripts identical for each seed. The triangle inequality under the common law of the estimator yields at least half their separation as a worst-case expected risk. For the affine-calibration case fix any one allowed gain and offset in the lower bound (the noise witness can be scaled by the fixed gain). The one or two calibration readings in the deterministic upper bound only change constants. It remains to show the uniform setting lower bound.

\paragraph{An energy-matched cube.}
Put $N=2m$ cells of equal length in a fixed strict subinterval of $I$. In each cell place two separated, nonnegative smooth translates of one rescaled bump, of height $\gamma/N$, width proportional to $1/N$, and derivative at most $C\gamma$. Subtract the second with a positive coefficient equal to the ratio of the two energy-weighted areas. These ratios are uniformly bounded above and away from zero because $e$ is. The resulting signed bump $b_i$ has zero energy, and $a_i=\int_I e|b_i|\ge c/N^2$. The cells are disjoint. With a common sufficiently small fixed $\gamma>0$, every function
\[
 f_X=\sum_{i=1}^N X_i b_i,\qquad X\in[-1,1]^N,
\]
obeys the original positivity, support, Lipschitz and amplitude caps and exact energy constraint. For any estimate $\widehat f$ in the loss space, form a scalar estimate
\[
 z_i=\operatorname{clip}_{[-1,1]}\left(a_i^{-1}\int_{\operatorname{supp}b_i} e\,\operatorname{sgn}(b_i)\widehat f\right).
\]
Since clipping cannot increase the distance to $X_i\in[-1,1]$, disjointness implies $\|\widehat f-f_X\|_{L^1(e)}\ge\sum_i a_i|z_i-X_i|$. Thus an estimator outside the bump span does not evade a coefficient lower bound.

\paragraph{A smooth compact prior and the unobserved tangent space.}
The following elementary Bayesian score estimate is useful in this physical problem. It is a finite-dimensional information lower bound, not a claim of priority for general approximation theory; see the broader results on adaptive linear information in \cite{KNU}. Draw the coordinates of $X$ independently with density $q(x)=15(1-x^2)^2/16$ on $[-1,1]$ and zero elsewhere. Its integral is one, its derivative vanishes at the endpoints, and
\[
 \int_{-1}^1 \frac{q'(x)^2}{q(x)}\,dx=\int_{-1}^1 15x^2\,dx=10.
\]
For the product density $p$ on $\mathbb R^N$ set $S(X)=\nabla\log p(X)$ at positive density. Then $\mathbb E\|S(X)\|_2^2=10N$.

Condition on the independent seed and the noiseless linear transcript. At every step the next row is fixed on the previous transcript fiber. Disintegrating its conditional density by that linear functional gives the product density restricted to the next affine slice, divided by its slice integral. The linear coarea Jacobian is constant on that slice and cancels; a redundant row adds no constraint. Inductively, on almost every realized transcript with positive slice normalization, the conditional density on its affine fiber $A$ is proportional to $p|_A$ with respect to its Euclidean volume. No differentiability of the adaptive row-selection map is required. Let $P$ be the orthogonal projector onto the direction space of $A$, of dimension $k\ge N-m$. Both $P$ and the clipped estimate $z$ are fixed on this fiber.

On $A$ integrate the divergence in its $k$ Euclidean directions of $p(X)P(X-z)$. This vector field is continuously differentiable and compactly supported on $A$; $p$ is extended by zero outside the cube and is $C^1$. Integration by parts yields the exact conditional identity
\[
 \mathbb E\big[ (X-z)\cdot P S(X)\mid\text{seed, transcript}\big]=-k .
\]
In particular the sign is independent of the estimator, even if it lies outside the affine fiber. Averaging first and then using Cauchy--Schwarz and $\|PS\|_2\le\|S\|_2$ gives
\begin{equation}
 \mathbb E\|X-z\|_2^2\ge\frac{(N-m)^2}{10N}.
 \label{score-lower}
\end{equation}
It is important not to replace the score energy by $10k$: the adaptive projector can depend on the unknown through the transcript. The bound above uses the unconditional $10N$, valid for every measurable adaptive policy. All coordinates of $z$ and $X$ are in $[-1,1]$, so $\|X-z\|_1\ge\|X-z\|_2^2/2$. Consequently
\[
 \mathbb E\|\widehat f-f_X\|_{L^1(e)}
 \ge \frac{c}{N^2}\frac{(N-m)^2}{20N}
 =\frac{c}{160m}.
\]
The expectation is over a prior wholly inside the admissible class and the independent seed. Therefore some fixed input has expected loss at least this large (or the worst-case supremum does). The argument uses exact data, which is an allowed error choice at any $\delta\ge0$. It applies to adaptive and randomized measurements in the physical model because each scalar at fixed setting is linear in $X$ plus a known constant. Taking the maximum with the noise lower bound proves the theorem. Thus to reconstruct with worst-case expected accuracy $r$ above the noise floor requires order $1/r$ settings, whereas a single randomized setting can answer the null-testing question at the floor.

\section{Statistical quadrature reads: a noise-floor dichotomy}
\label{gaussianshots}
A fixed absolute accuracy on a scalar expectation is not the
same resource as a number of physical fluctuation measurements.
To isolate that distinction we retain the exact same positive
band $I$, prior on $f$, energy weight $e$, coupling $g$, time $T$
and real switch class, but explicitly specify a different
statistical readout. Each independent preparation yields one
real centered Gaussian outcome at the chosen switch, with
calibrated variance
\[
 V_{s,\eta}(f)=\eta\|s\|_2^2+
       \int_I g(\omega)[n_\beta(\omega)+1/2+f(\omega)]
                     |\widehat s(\omega)|^2\,d\omega,\quad \eta\ge0.
 \tag{G.1}
\]
The vacuum term and the reference are known exactly. This is a
band-isolated Gaussian quadrature model, as opposed to a general
thermality criterion or a statement about non-Gaussian detectors
(the general Gaussian-measurement framework is well established
\cite{gaussian}). The term $\eta\|s\|_2^2$ models an additional
known white readout variance. In particular $\eta=0$ assumes
no background outside the selected band and unlimited relative
readout of even an extremely small variance. The choices
$\eta=0$ and any fixed $\eta>0$ have qualitatively different
answers. We do not impose arbitrary absolute noise on the
outcomes or introduce coherent multi-preparation control.
Each setting may depend on the previous Gaussian outcomes and
a private random seed; the occupation is fixed independently
of that seed. The hard budget $N$ counts individual independent
preparations, including repeat measurements of any one switch.

Let $r_{\eta,N}$ denote the minimum testing separation in
$L^1(e)$ for distinguishing $f=0$ from all physical $f$ with
$\|f\|_{L^1(e)}\ge r_{\eta,N}$, at any fixed two-sided error
strictly below $1/2$. Let $R_{\eta,N}$ be the minimum worst-case
expected reconstruction loss in $L^1(e)$.
\begin{theorem}[Sharp Gaussian-shot dichotomy]\label{gaussiantheorem}
For the physical class and switch constraints fixed in this
paper, as $N\to\infty$,
\[
 \begingroup\renewcommand{\arraystretch}{1.3}\begin{array}{c|cc}
 &r_{\eta,N}&R_{\eta,N}\\ \hline
 \eta=0 &\Theta(N^{-1/2})&\Theta(N^{-1/3})\\[2pt]
 \eta>0\ \text{fixed}&
 \Theta(\log\log N/\log N)&
 \Theta(\log\log N/\log N).
 \end{array}\endgroup
\]
The lower bounds hold for arbitrary randomized adaptive real
switches in (G.1). The upper bounds use the same finite-time
real switches. At $\eta>0$ even one privately randomized
setting repeated for the full statistical budget suffices
for testing at the logarithmic scale. At $\eta=0$ the
parametric testing rate follows from a multiscale randomized
finite menu; reconstruction has a different rate.
The fixed-floor proof alone has constants depending on $\eta$.
The following section supplies the uniform crossover.
\end{theorem}

\paragraph{Relative measurements and density of real switches.}
Put $n_0=n_\beta+1/2$ and $h=f/n_0$. The functions $h$ have
uniform bounded sup and Lipschitz constants, since $n_0$
is positive and smooth on the fixed band. Their unweighted
$L^1$ norms are equivalent to $\|f\|_{L^1(e)}$.
Under the zero-floor model, for every nonzero real switch set
\[
 d\mu_s(\omega)=
 \frac{g(\omega)n_0(\omega)|\widehat s(\omega)|^2\,d\omega}
      {V_{s,0}(0)} .
\]
The denominator is nonzero by uniqueness of the analytic
Fourier transform of a compactly supported nonzero switch.
Dividing the real report by its known reference standard
deviation gives variance $1+\int h\,d\mu_s$.
These ratios are bounded above and bounded away from zero
uniformly in all inputs, since $n_\beta+f>0$ and the vacuum
term is fixed. Scaling $s$ by a nonzero real constant leaves
the relative variance and $\mu_s$ unchanged.

The restrictions to $I$ of Fourier transforms of real
$C_c^\infty((0,T))$ functions are dense in complex $L^2(I)$
regarded as a real Hilbert space. To prove this, a supposed
orthogonal $v\in L^2(I)$ would satisfy
$\Re\int_I\overline v(\omega)e^{i\omega t}\,d\omega=0$
for $0<t<T$. It is half the Fourier transform of the
Hermitian extension of $\overline v$ to the opposite
band $-I$, a compactly supported $L^1$ function.
Its entire extension vanishes on an open interval and
hence everywhere. Fourier uniqueness and the disjoint
positive and negative bands imply $v=0$. This is a
density result, not a stability bound for finite-time
Fourier inversion. For these localized nonnegative spectral
weights one may also construct the switches explicitly by
polynomial approximation. Take the earlier short real pulse
$p$ with $|\widehat p|$ bounded below on $I$, choose a smooth
nonnegative target amplitude $b(\omega)$ supported in the desired
neighborhood, and approximate $b(\omega)/|\widehat p(\omega)|$
uniformly by a real polynomial $P(\omega^2)$ (the coordinate
$\omega\mapsto\omega^2$ is one-to-one on $I$).
If $P(z)=\sum_j a_j z^j$, the real compactly supported switch
$\sum_j (-1)^j a_j p^{(2j)}$ has Fourier transform
$P(\omega^2)\widehat p(\omega)$.
Its magnitude approximates $b$ on $I$. Rescale only after
this construction; this may cost absolute signal strength.

For any desired $\omega_*$ in the band, any neighborhood
of it intersected with $I$ of positive Lebesgue length,
and any accuracy $\epsilon>0$, choose a nonzero $L^2$
spectral function supported on that small neighborhood and
approximate it by such a real switch. Weighted squared
magnitudes converge in $L^1$ by Cauchy--Schwarz and
boundedness of $g n_0$; their normalized probabilities
therefore converge in TV to the corresponding localized
probability. After enforcing $\|s\|_2\le1$ by rescaling,
the probabilities are unchanged. Choosing a sufficiently
small neighborhood and sufficiently good approximation
gives uniformly for the whole Lipschitz class
\[
          \left|\int h\,d\mu_s-h(\omega_*)\right|\le\epsilon.
          \tag{G.2}
\]
Only a finite preselected grid of such switches will be
needed at any finite statistical budget. The unnormalized
reference variance may become exceedingly small;
normalizing it without an additive floor is the decisive
resource in (G.1). Fixed positive time alone does not
forbid highly selective \emph{normalized} band filters,
but no usable absolute signal strength is asserted.

For reference, if a real normal variable of centered
variance in a fixed compact interval of $(0,\infty)$
is measured $m$ times independently, its average
squared value has mean equal to that variance, expected
absolute error $O(m^{-1/2})$, and for bounded tolerances
$t$ an error tail at most $2e^{-c m t^2}$, with uniform
constants. These follow from variance $2\sigma^4/m$ and
the moment-generating function of the chi-square law.
The same concentration holds for bounded variances
on an interval $[0,C]$ for absolute accuracy, by rescaling
and treating zero variance directly. For two centered
normal laws with ratios of variances in a fixed compact
positive set, KL is bounded by a constant times the
squared normalized variance difference:
$D(N(0,a)\|N(0,b))=(a/b-1-\log(a/b))/2$.

\paragraph{Zero floor: reconstruction upper bound.}
Use a regular midpoint grid in $I$ of $m$ cells and (G.2)
with $\epsilon=m^{-1}$ at each midpoint. Repeat each
switch $\lfloor N/m\rfloor$ times and estimate its
relative variance minus one. A piecewise constant
estimate of $h$ from these clipped estimates, multiplied
by $n_0$, has worst-case expected $L^1(e)$ error
$O(m^{-1}+\sqrt{m/N})$, using Lipschitz regularity,
(G.2) and the Gaussian sample variance bound.
Take $m\asymp N^{1/3}$.

\paragraph{Zero floor: reconstruction converse.}
Use the energy-matched disjoint bump construction from
Section 6 with $m$ cells and coefficient signs
$X\in\{-1,1\}^m$. Each bump $b_i$ is supported in cell
$i$, has $\int e b_i=0$, $\|b_i\|_\infty\le C/m$,
and energy-weighted absolute area $a_i\ge c/m^2$.
All signed inputs $f_X=\sum X_i b_i$ are legal physical
occupations. Write $X^{(i)}$ for the input with sign
$i$ reversed, and $P_X$ for the joint seed and complete
Gaussian transcript law of any fixed policy.
For each chosen switch, definition of $\mu_s$ gives
relative variance difference between the two inputs at
most $(C/m)\mu_s(\operatorname{supp} b_i)$.
The conditional KL upper bound is at most
$C m^{-2}\mu_s(\operatorname{supp}b_i)^2$.
Under adaptive choice, the same history determines the
same selected switch in the two models. Summing the
conditional KL chain under $P_X$ over $i$ uses
disjoint supports and
$\sum_i\mu_s(\operatorname{supp}b_i)^2\le1$ at every
history. Pad shorter policies with ignored trials.
It follows that
\[
 \frac1{2^m m}\sum_X\sum_{i=1}^m D(P_X\|P_{X^{(i)}})
                           \le C N/m^3 .
\]
For any estimated function, estimate each sign by the
sign of its energy-weighted integral against
$\operatorname{sgn} b_i$ on the cell (ties assigned
arbitrarily). If that inferred sign differs from $X_i$,
the $L^1(e)$ error on its cell is at least $a_i$.
Pairing $X$ with $X^{(i)}$ gives average binary sign
error at least $(1-\operatorname{TV}(P_X,P_{X^{(i)}}))/2$, after
averaging both directions over the cube. By Pinsker
and Cauchy--Schwarz the mean TV of those pairs is
at most $\sqrt{CN/m^3}$. Choose $m$ a sufficiently
large constant times $N^{1/3}$, so at least a fixed
positive fraction of signs err on average. The
worst-case expected function loss is therefore at
least $c/m$. This is an actual positive energy-matched
cube and not a lower bound for an unphysical unconstrained
noise oracle.

\paragraph{Zero floor: testing upper bound.}
We give a more efficient decision than reconstruction.
Fix a small desired separation $r>0$. Choose a grid
of mesh $O(r)$ and localizing switches (G.2) with
sufficiently small fixed multiple of $r$ as error,
so that for an alternative with $\|f\|_{L^1(e)}\ge r$,
the average absolute relative deviation
$\theta_i=\int h\,d\mu_{s_i}$ over the uniform grid
is at least $c_0 r$ for some fixed $c_0>0$.
Under the null all $\theta_i$ are exactly zero. The
absolute deviations are uniformly bounded by a fixed $H$.
Let $a_j=(c_0r/4)2^j$, $j=0,1,\ldots,J$,
where $J$ is large enough that $a_J\ge H$.
At scale $j$ sample $M_j=\lceil C a_j/r\rceil$
grid points independently, uniformly with replacement.
At each sampled point perform
\[
    n_j=\left\lceil C' a_j^{-2}
              (1+j+\log M_j)\right\rceil
\]
independent measurements, and reject the null if any
relative variance estimate deviates from one by at
least $a_j/2$ at any tested point.
Here $C,C'$ may be chosen depending on the fixed error
target. Normal-square concentration makes the type-I
error per point at most a summable allocated error
$\epsilon 2^{-j-1}/M_j$; the dimensionless $a_j$
are bounded above by $2H$. If $|\theta_i|\ge a_j$,
the point triggers rejection with conditional probability
at least $3/4$ by the same concentration estimate.
Writing $p_j$ for the fraction of grid points with
$|\theta_i|\ge a_j$, the tail-sum inequality
$x\le a_0+2\sum_{a_j\le x}a_j$ on $[0,H]$
implies $\sum_j a_jp_j\ge c_1 r$.
Independent selection and fresh preparations bound the
alternative miss probability by
$\prod_j(1-3p_j/4)^{M_j}\le\exp(-c_2 C)$.
The total deterministic cap $\sum_j M_j n_j$
is $O(r^{-2})$: its main terms are bounded by
$C r^{-2}\sum_{j\ge0}2^{-j}(1+j)$, plus $O(r^{-1})$
from rounding and the finitely many upper-scale terms.
This achieves $r_{0,N}=O(N^{-1/2})$ without
assuming every alternative is spatially diffuse in
frequency. For the converse fix one smooth nonzero
energy-matched signed bump combination and scale it
to distance $r$; it is legal at small $r$. Every
relative variance differs from the null by at most
$C r$. The conditional Gaussian KL chain gives
$D(P_f\|P_0)\le CNr^2$ for any adaptive policy.
Pinsker's inequality with the chosen fixed error
forces $r\ge c N^{-1/2}$.

\paragraph{Any fixed positive floor.}
Normalize nonzero settings to unit norm: (G.1) is
homogeneous of degree two in $s$, so the observation
can be rescaled when the switch norm is smaller.
Zero switches carry no information. For the normalized
settings the reference variance is at least $\eta>0$
and all variances are uniformly bounded above and below.
The preceding all-settings moment-cancelled witness
has distance $\ge c/n$ and absolute variance difference
$\le C(C_0/n)^n$ at every allowed normalized switch.
Thus the Gaussian KL for the two fixed inputs
over any randomized adaptive $N$-shot policy is
$\le C_\eta N(C_0/n)^{2n}$. Choose
$n$ a sufficiently large fixed multiple of
$\log N/\log\log N$. This yields the testing
lower and, by the two-input loss triangle and TV
bound, the same reconstruction lower.

For reconstruction take the previous deterministic
translated-pulse design with
$m\asymp\log N/\log\log N$ settings, using $N/m$
independent measurements each. The empirical absolute
variance minus the known reference estimates the
calibrated $Y_s(f)$. Uniform variance concentration
and a union bound give all setting errors at most
$C\sqrt{m\log N/N}$ except with probability $O(N^{-2})$.
The deterministic reconstruction theorem then gives
expected loss $O(\log\log N/\log N)$ (clip or
choose a fit of bounded norm on failure). For testing,
use the earlier one-setting randomized real pulse
family, repeated $N$ times at its chosen setting.
The absolute empirical error is at most
$C_\epsilon N^{-1/2}$ with any prescribed fixed confidence;
the previously proved single-setting testing theorem
applies to this event and randomized choice, with its
bounded-error guarantee. Splitting the total error
budget between the sampling failure and the random-setting
failure gives the same logarithmic radius. This
completes the proof of Theorem~\ref{gaussiantheorem}.

The zero-floor model is useful as a sharp negative
control for claims that finite time alone implies a
logarithmic shot bound. Its improvement uses arbitrary
real switches with potentially vanishing signal strength
and perfect relative variance calibration. A fixed
positive background restores the logarithmic rate.
Neither case is a hardware cost guarantee: measurement
backaction, band isolation, dynamic range, gain drift,
minimum signal requirements and uncertain background are separate questions.

\section{Uniform crossover: how small must the variance floor be?}
\label{crosssec}
The preceding dichotomy leaves a practical resource question:
a variance floor that improves with the number of preparations
need not behave as either a fixed floor or an ideal zero floor.
We resolve this joint limit in the same model, with the
floor known to the experimenter. Fix a finite positive
upper bound $\eta_*$ in the units of (G.1).
For $0<\eta\le\eta_*$ define
\[
 \mathcal L_{N,\eta}=\log(e^e N(\eta_*/\eta)^2),
 \qquad b_{N,\eta}=\frac{\log\mathcal L_{N,\eta}}{\mathcal L_{N,\eta}},
 \qquad b_{N,0}=0 .
\]
\begin{theorem}[Uniform shot--floor crossover]\label{crossthm}
For all sufficiently large $N$, uniformly in every known
$\eta\in[0,\eta_*]$, the testing radius and reconstruction risk
defined in Section~\ref{gaussianshots} satisfy
\[
 \begin{split}
 r_{\eta,N}&\asymp\max\{N^{-1/2},b_{N,\eta}\},\\
 R_{\eta,N}&\asymp\max\{N^{-1/3},b_{N,\eta}\}.
 \end{split}
 \tag{C.1}
\]
Both converses cover randomized adaptive policies and a hard
shot cap. Both upper bounds use real smooth compactly supported
switches under the original time and norm constraint.
Constants depend only on the fixed model, fixed testing error
and $\eta_*$, not on the sequence of floors.
\end{theorem}

In particular any polynomially decreasing floor still gives
the logarithmic rate. For $\eta/\eta_*=\exp(-N^a)$ with
fixed $a>0$, the additional radius is of order
$N^{-a}\log N$. Up to constant factors in the logarithm,
the ideal testing rate requires
$\log(\eta_*/\eta)\gtrsim \sqrt N\log N$;
for reconstruction the threshold is
$N^{1/3}\log N$. Here retaining a rate means bounded
multiplicative loss, not attaining a limiting prefactor.

\paragraph{A quantitative real switching lemma.}
Given $m\ge2$ and any $\omega_*\in I$, there is a real
nonzero unit-norm legal switch $s$ such that
\[
 \int_I|\omega-\omega_*|\,d\mu_s(\omega)\le C/m,\qquad
 V_{s,0}(0)\ge \exp[-C m\log(m+1)].
 \tag{C.2}
\]
Choose a fixed real nonnegative short pulse $p$ of unit norm,
with $\inf_I|\widehat p|>0$, supported in the interior of the
time interval. Pick a fixed positive $\tau$ small enough for
all translates by $[-\tau,\tau]$ to remain inside $(0,T)$ and
$\tau\omega_1<\pi/2$. Write $\Delta=\tau/m$ and let
$z=\cos(\Delta\omega)$, affinely rescaled as $x=A_\Delta z+
B_\Delta$ to $[-1,1]$. The derivative $|dx/d\omega|$ has
uniform upper and positive lower bounds, and
$|A_\Delta|+|B_\Delta|\le C m^2$, as in the earlier
translated-pulse proof. Put $x=\cos\theta$,
$x(\omega_*)=\cos\theta_*$, $0\le\theta,\theta_*\le\pi$.

Using the classical Fejér kernel, set the even trigonometric polynomial amplitude
\[
 F_m(t)=\frac1m\left|\sum_{k=0}^{m-1}e^{ikt}\right|^2,\qquad
 P_m(\cos\theta)=F_m(\theta-\theta_*)+F_m(\theta+\theta_*).
\]
Its evenness makes $P_m$ a real polynomial in $x$ of degree
at most $m-1$. The spectral probability uses the square
of this amplitude, not the amplitude itself. The sine
quotient gives $F_m(t)\le C m/(1+m\,d(t,2\pi\mathbb Z))^2$
and $F_m(t)\ge c m$ when $|t|\le 1/(2m)$.
Here $d$ denotes angular distance to $2\pi\mathbb Z$.
On $[0,\pi]$ both angular distances for the two terms are
at least $|\theta-\theta_*|$, including near either endpoint.
Let $u=|\theta-\theta_*|$.
Because $g n_0|\widehat p|^2$ is bounded above and below,
the reference spectral mass of the unnormalized amplitude
$P_m(x(\omega))\widehat p(\omega)$ is comparable to
\[
 D=\int_0^\pi P_m(\cos\theta)^2\sin\theta\,d\theta .
\]
Integrating on $|\theta-\theta_*|\le1/(2m)$ inside $[0,\pi]$
yields $D\ge c(m\sin\theta_*+1)$. Indeed integrate
over an interval of length $1/(4m)$ at distances between
$1/(4m)$ and $1/(2m)$ toward the center of $[0,\pi]$:
there $\sin\theta\ge c(\sin\theta_*+1/m)$, by the sine
addition formula outside the middle third and a uniform
positive lower bound otherwise.
On the whole interval use
$\sin\theta\le\sin\theta_*+u$ and the kernel bound:
\[
 \int_0^\pi u P_m(\cos\theta)^2\sin\theta\,d\theta
 \le C m^2\int_0^\infty
       \frac{u(\sin\theta_*+u)}{(1+mu)^4}\,du
 \le C(\sin\theta_*+m^{-1}).
\]
Dividing by $D$ proves angular average error $O(1/m)$,
hence frequency error $O(1/m)$ by
$|\cos\theta-\cos\theta_*|\le u$ and the inverse
Jacobian. Both estimates remain valid for the actual
positive weight; no smoothness of $g$ or $e$ is used.

To realize this amplitude, expand
$P_m(A_\Delta z+B_\Delta)=\sum_{j=0}^{m-1}c_j T_j(z)$
in Chebyshev polynomials. The cosine coefficients of
$P_m(\cos\theta)$ are bounded by an absolute constant
(by expanding the finite sum defining $F_m$);
using $|T_j(y)|\le(1+2|y|)^j$ on the real line gives
$\sup_{|z|\le1}|P_m(A_\Delta z+B_\Delta)|
\le (Cm)^{Cm}$. Cosine orthogonality then yields
$\sum_j |c_j|\le (Cm)^{Cm}$, with changed constants.
For $p_t(u)=p(u-t)$ the actual real switch
\[
 \widetilde s=c_0 p+\sum_{j=1}^{m-1}
            c_j\,\frac{p_{j\Delta}+p_{-j\Delta}}2
\]
has Fourier transform precisely
$P_m(x(\omega))\widehat p(\omega)$. It has norm at most
$\sum_j|c_j|$ and nonzero reference weight at least $c$;
after division by its norm its reference variance is
at least $\exp[-C m\log(m+1)]$. This proves (C.2).
Large cancellations among translates are allowed by the
mathematical switch class; a coefficient budget, waveform
control precision or independent errors on components
would describe a different resource.

\paragraph{Uniform lower bounds.}
A zero-floor protocol can simulate every known positive-floor
protocol: at each step take its zero-floor Gaussian outcome,
add an independent centered Gaussian with variance
$\eta\|s\|_2^2$, and feed the sum into the positive-floor policy.
This uses one preparation per simulated shot. Hence the
zero-floor converses apply throughout, including adaptivity
and randomization. For $\eta>0$, normalize each nonzero
switch to unit norm. In (G.1), ratios of all physical
variances to the null variance stay in a uniform compact
positive interval (adding a common nonnegative term preserves
the zero-floor ratio bounds). The null variance is at least
$\eta$. The simultaneous physical moment-cancelled witness
of Section 2.2 thus has conditional KL at most
$C\eta^{-2}(C_0/n)^{2n}$ per preparation; its distance from
zero is at least $c/n$. The KL chain for adaptive settings
under this fixed witness gives at most
$C N\eta^{-2}(C_0/n)^{2n}$. With
$n=\lceil C_1\mathcal L_{N,\eta}/\log\mathcal L_{N,\eta}\rceil$
and sufficiently large fixed $C_1$, the bound is arbitrarily
small uniformly as $N\to\infty$: indeed $N\eta^{-2}=
\eta_*^{-2}\exp(\mathcal L_{N,\eta}-e)$, while
$n\log(n/C_0)\ge c C_1\mathcal L_{N,\eta}$ for large
$\mathcal L_{N,\eta}$. Pinsker's bound gives the additional
testing obstruction and two-point reconstruction obstruction
of order $b_{N,\eta}$. Combining with the zero-floor bounds
proves the two lower orders in (C.1).

\paragraph{Uniform upper bounds.}
For $\log(\eta_*/\eta)\le\log N$, use the absolute-variance
estimation designs from Section~\ref{gaussianshots}.
Their variance upper bound is independent of
$\eta\in[0,\eta_*]$, the known reference is subtracted,
and the absolute concentration and reconstruction/testing
bounds are therefore uniform. They give order
$\log\log N/\log N\asymp b_{N,\eta}$ in this region.

Otherwise let $D_\eta=\log(\eta_*/\eta)>\log N$ and
$K_\eta=D_\eta/\log D_\eta$, with $K_0=\infty$.
For sufficiently large $N$, choose all localizing switches
from (C.2) with $m\le c K_\eta$, where $c$ is a
sufficiently small model constant; when $\eta=0$ there is
no degree restriction. Then $V_{s,0}(0)\ge\eta$ since
$C m\log(m+1)\le D_\eta/2$ for positive $\eta$ and
large $N$. The known attenuation factor
\[
 a_s=\frac{V_{s,0}(0)}{\eta+V_{s,0}(0)}
 \in[1/2,1]
\]
relates measured normalized variance to the ideal
relative deviation, $1+a_s\int h\,d\mu_s$. Subtracting
one and dividing by $a_s$ preserves all Gaussian-square
mean-error and concentration rates with uniform constants.
For reconstruction take $m$ a sufficiently small constant
times $\min(N^{1/3}, K_\eta)$, rounded down, and the midpoint
design of Section~\ref{gaussianshots}. Its approximation
error by (C.2) is $O(1/m)$ and its statistical error
$O(\sqrt{m/N})$, yielding the second upper order.
For testing use a desired separation
$r=C_2\max\{N^{-1/2},1/K_\eta\}$ and choose
$m=\lceil C_3/r\rceil$ with fixed large $C_3$ to make
the localization bias in (G.2) a sufficiently small multiple
of $r$. The midpoint grid can have mesh $O(r)$ independently
of this chosen degree. Choose $C_2$ large so
$m\le cK_\eta$ (for positive $\eta$) and the multiscale
randomized test from Section~\ref{gaussianshots}, using
attenuation-corrected sample variances, costs at most $N$
shots with the same fixed two-sided error.
Rounding does not affect the result, since the candidate
radii tend uniformly to zero in this region.
Here $K_\eta^{-1}\asymp b_{N,\eta}$ for $\eta>0$;
at zero both terms are interpreted as zero.
This proves the first upper order and completes (C.1).

The result quantifies the cost in this specified
variance model, not an assertion that a given experimental
detector can lower its noise floor to these values.
Additional repetitions alone cannot restore the ideal
power-law rates at a fixed positive floor. The crossover requires accurately
known floor and reference, exact energy datum, band isolation,
independent Gaussian reports and arbitrary real waveform
control under the stated $L^2$ cap. It does not grant the
same rates under unknown floor, out-of-band response, a
minimum variance constraint or quantum joint measurements.

\section{Unknown waveform calibration: an exact alias even at zero readout floor}
\label{waveform}
An arbitrarily small \emph{known} white readout variance in Theorem~\ref{crossthm}
can in principle be averaged away. We now test a different resource:
accurate implementation of the commanded switch. We retain the zero
additional floor of (G.1), including the known reference, fixed band,
duration, physical prior and exact energy datum.
The command $s\in C_c^\infty((0,T);\mathbb R)$, $\|s\|_2\le1$,
is implemented by a fixed but unknown Borel map $A$ with
\[
 A(0)=0,\qquad A(s)\in C_c^\infty((0,T);\mathbb R),\quad
 \|A(s)\|_2\le\|s\|_2,\qquad
 \|A(s)-s\|_2\le\epsilon\|s\|_2.\tag{W.1}
\]
Borel measurability is with respect to the $L^2$ topology.
The map is fixed before the private seed and all trials and no direct
readout of the implemented waveform is available. It need not be linear.
A fresh preparation gives $N(0,Q_f(A(s)))$, where
$Q_f(s)=V_{s,0}(f)$. Only the nominal $Q_0(s)$ is calibrated.
The error bound is relative to the command norm, not to its exceptionally
small band signal. This model does not rely on switching drift or
detector noise. The minimax nuisance ranges over maps (W.1) in
both hypotheses; the actual map is not required to be the same
across two distinct admissible parameter worlds.
Imperfect forward models are a general inverse-problem setting
\cite{imperfect}; the precise switch constraint and its alias below are
specific to this measurement problem.

\begin{theorem}[Waveform precision and shot complexity]\label{waveformthm}
For sufficiently small fixed $\epsilon_0>0$, put
\[
 D_\epsilon=\log(e^e/\epsilon),\qquad
 b_\epsilon=\frac{\log D_\epsilon}{D_\epsilon}\quad
 (0<\epsilon\le\epsilon_0),\qquad b_0=0.
\]
Uniformly for $0\le\epsilon\le\epsilon_0$ and sufficiently large $N$,
the respective testing radius and expected reconstruction risk are
\[
 r_{N,\epsilon}\asymp\max\{N^{-1/2},b_\epsilon\},\qquad
 R_{N,\epsilon}\asymp\max\{N^{-1/3},b_\epsilon\}.
 \tag{W.2}
\]
Both converses permit arbitrary adaptive randomized commands with
a hard shot cap. For every fixed $\epsilon>0$ in the range there are
two admissible physical occupations (one thermal) separated by
at least $c b_\epsilon$ and two fixed maps in (W.1) that give exactly
the same Gaussian variance for \emph{every} command. Even unlimited
shots cannot remove that ambiguity. The maps can moreover be odd
and positively homogeneous on the command ball, hence commute
with all legal real scalar changes of command.
\end{theorem}

\paragraph{Uniform exact matching by legal waveforms.}
All $Q_f$ are nonnegative quadratic forms and bounded by
$C\|s\|_2^2$, uniformly in the physical class. Their associated
symmetric real bilinear forms obey Cauchy--Schwarz.
There is a single unit short real smooth pulse $p$ as constructed
above and a constant $b>0$ such that $Q_f(p)\ge b$ for every physical
$f$ (the positive vacuum contribution alone suffices).
For any two such forms $Q_0,Q_1$ with
\[
 \sup_{\|s\|_2=1,\,s\text{ legal}}|Q_0(s)-Q_1(s)|\le\delta
 \le bt^2/4,\qquad t=\epsilon/2\le1/2,\tag{W.3}
\]
we build the matching maps. Work first at unit commands.
Write $v_+$ and $v_-$ for the larger and smaller of the
two nominal form values at a command $s$.

If $v_+\ge bt/4$, keep the smaller-form command unchanged.
In the larger form, shrinking to $(1-t)s$ lowers the value by
$(2t-t^2)v_+\ge t v_+\ge bt^2/4\ge v_+-v_-$.
The exact value $v_-$ is attained by the scalar
$\sqrt{v_-/v_+}\in[1-t,1]$. This keeps the norm and
relative error caps.

If $v_+<bt/4$, keep the larger-form command unchanged.
For the smaller form choose $\sigma\in\{-1,1\}$ so its
bilinear cross term between $s$ and $\sigma p$ is nonnegative.
Along $s_u=(1-u)s+u\sigma p$, $0\le u\le t$,
the norm never exceeds one and the distance from $s$ is at most
$2t=\epsilon$. At $u=t$ the increase over $v_-$ is at least
\[
 ((1-t)^2-1)v_-+t^2 b
 \ge bt^2-2t v_->bt^2/2.
\]
Continuity thus gives a point of exact value $v_+$.
All implemented switches are real smooth with support strictly in
the same duration; no extra signal carrier is introduced.

Equal values can use the identity. These selections define two
Borel maps: labels use comparisons of continuous forms, the scalar
root in the first case is explicit, and in the second case with
strictly unequal values the quadratic crossing has a unique
nonnegative root in the segment (or equivalently is selected by
bisection). Ties for the cross term can use the sign of the first
nonzero coefficient of $s$ in a fixed real orthonormal basis of
$L^2$, making the selected sign odd under $s\mapsto-s$; all form
comparisons are even. Choose the same tie rule for the two
worlds. Extend to each nonzero command by multiplying the selected
waveform of $s/\|s\|_2$ by $\|s\|_2$.
This proves homogeneity, oddness, legality, and exact equality
of the two actual form values on the entire command ball.
No auxiliary reading is assumed. In particular the construction
precommits both nuisance maps prior to all settings and random seeds;
it never chooses the physical occupation after seeing a query.

\paragraph{Converse.}
Identity maps are admissible, so the zero-floor statistical converses
of Section~\ref{gaussianshots} give the first terms in (W.2).
The actual positive energy-matched moment-cancelled alternative of
Section 2.2 has $\|f_n\|_{L^1(e)}\ge c/n$ and simultaneously
$\sup_s|Q_{f_n}(s)-Q_0(s)|\le C(C_0/n)^n$.
For $n=\lceil C_1 D_\epsilon/\log D_\epsilon\rceil$
with sufficiently large fixed $C_1$ and $\epsilon_0$ small,
the last bound is at most $b\epsilon^2/16=bt^2/4$.
Equation (W.3) therefore matches all zero-floor Gaussian readouts
exactly. The same conditional law after every history gives
identical full transcript laws, including the seed and stopping
rule, for every adaptive randomized protocol. The worst testing
error for this pair is at least $1/2$ and the expected reconstruction
loss at least half their separation by the triangle inequality.
This is not merely a small KL bound. It proves the additional
terms in (W.2) even without a finite shot cap.

\paragraph{Upper bounds with real finite-time switches.}
Let $s$ be unit norm and $v=Q_0(s)>0$. By the vacuum and occupation
bounds, $Q_f(s)$ is comparable to $v$ uniformly over the prior.
With $d=A(s)-s$, the bilinear inequality and (W.1) give
\[
 |Q_f(A(s))-Q_f(s)|\le C(\epsilon\sqrt v+\epsilon^2).
 \tag{W.4}
\]
Thus normalizing each report by the known $\sqrt v$ creates a
variance bias at most $C(\epsilon/\sqrt v+\epsilon^2/v)$
in the nominal relative variance. Note that the implemented
reference variance itself is not known.
For degree $m\ge2$ use the actual translated-pulse localization
(C.2), for which $v\ge\exp[-C m\log(m+1)]$ and frequency
localization bias is $O(1/m)$. Write $K_\epsilon=D_\epsilon/\log D_\epsilon$,
$K_0=\infty$. For $m\le c K_\epsilon$ with $c$ a small
model-dependent constant, (W.4) is bounded by $C\epsilon^{1/2}$
after reducing $\epsilon_0$; this is $o(1/m)$ uniformly in the
allowed degrees as $\epsilon\downarrow0$.
At zero error the bias is absent. The normalized variances remain
in a fixed compact positive interval. With fixed $A$, repeated
measurements at a chosen command are independent Gaussians
with that one variance.

For reconstruction choose $m$ a small constant times
$\min(N^{1/3},K_\epsilon)$, rounded to an integer,
and apply the actual midpoint design of Section~\ref{gaussianshots}.
The integrated error is bounded by $C(m^{-1}+\sqrt{m/N})$;
the two deterministic localization and waveform biases enter
the first term. This yields the asserted reconstruction order.
For testing take $r=C_2\max(N^{-1/2},K_\epsilon^{-1})$,
with $C_2$ sufficiently large. Choose degree
$m=\lceil C_3/r\rceil$ with $C_3$ sufficiently large that
localization bias is a small fraction of $r$, and satisfy
$m\le cK_\epsilon$ by the choice of $C_2$. At every
command on the regular grid of mesh $O(r)$ the waveform bias is
then less than $a_0/8$, where $a_0=c_0r/4$ is the first
threshold in the multiscale test of Section~\ref{gaussianshots}.
Under the null it is the only mean bias; under an alternative
the nominal deviation is unchanged from that test.
At threshold $a_j/2$ the null has a margin at least $3a_j/8$,
and each nominal $|\theta_i|\ge a_j$ has the same margin
for rejecting the null. Normal-square concentration with enlarged
fixed constants therefore gives precisely the same summable
false-alarm bounds and independent-grid miss bound and a hard
cost $O(r^{-2})\le N$. If a prescribed $m$ is too small for
the construction or $r$ exceeds the diameter of the prior,
the bounded prior gives the trivial constant upper bound, which is
within fixed constants of the right side of (W.2).
Both upper bounds are uniform in the unknown fixed map.
This establishes (W.2).

For example reducing the waveform error only as a power of $N$
still leaves both rates logarithmic, even though there is no white
readout floor. To recover the ideal rates requires respectively
$\log(1/\epsilon)\gtrsim\sqrt{N}\log N$ and
$\log(1/\epsilon)\gtrsim N^{1/3}\log N$, in order up to constants.
Unlike known variance noise, fixed positive waveform error produces
an exact identification barrier. No assertion is made for a fixed
unknown \emph{linear} calibration operator, a fully measured
implemented waveform, a known restricted hardware model, a jointly
varying positive variance floor, or general KMS thermality.

\section{Time-invariant calibration has a different sharp precision law}
\label{linearcal}
The broad norm-relative calibration class (W.1) includes
nonlinear transformations of a commanded waveform.
In particular, its small absolute error need not be small
relative to the actual isolated-band amplitude. A stable
linear time-invariant implementation cannot generally move
a faint spectral component into a bright one at will.
We determine the changed rate under a specified causal
calibration mechanism, including actual positive energy-matched
aliases. The algebraic multiplicative ambiguity is related
to blind deconvolution (cf.~\cite{blind}); the energy and
endpoint constraints and Gaussian shot metrics here are different.

Fix a maximum delay $0<D<T$. The commands are real smooth
switches supported strictly in $(0,T-D)$, with $L^2$ norm
at most one, and the implemented switch is $A_hs=h*s$.
The unknown $h$ is a fixed real finite signed measure
supported in $[0,D]$ with
\[
        \|h-\delta_0\|_{\mathrm{TV}}\le\epsilon,\qquad
        \|h\|_{\mathrm{TV}}\le1.                         \tag{L.1}
\]
Here $\delta_0$ is unit instantaneous response and the
norm is total variation of a signed measure, not a
probability distance. Negative delayed taps are allowed.
The command interval reserves actual delay room, so
convolution outputs are smooth and supported strictly in
$(0,T)$ and satisfy (W.1) by Young's inequality.
All results below use zero additional detector floor, the
same band and physical prior, and the same exact independent
energy datum. The nuisance is fixed within each parameter
world but unknown to the observer; it can differ in two
admissible worlds. The fixed delay and duration are
not sent to zero in these rates.

\begin{theorem}[Causal linear calibration]\label{linthm}
For sufficiently small fixed $\epsilon_0>0$, uniformly for
$0\le\epsilon\le\epsilon_0$ and sufficiently large $N$,
the minimax testing radius and reconstruction risk under (L.1)
are respectively
\[
   r_{N,\epsilon}^{\mathrm{LTI}}
       \asymp\max\{N^{-1/2},\epsilon\},\qquad
   R_{N,\epsilon}^{\mathrm{LTI}}
       \asymp\max\{N^{-1/3},\epsilon\}.                  \tag{L.2}
\]
The lower bounds allow arbitrary adaptive randomized
commands and stopping under a hard shot cap. For every
sufficiently small $\epsilon>0$, exact aliases of
separation at least $c\epsilon$ occur even for two filters
having at most four causal taps at the same fixed delays.
Thus a genuine irreducible linear-size error remains;
the logarithmic error (W.2) is not necessary in this class.
\end{theorem}

\begin{proof}
Use the Fourier convention of Section 1 and set
$H(\omega)=\int e^{i\omega t}dh(t)$.
The bound $|H-1|\le\epsilon$ holds throughout the
real frequency axis. Thus $1-\epsilon\le|H|\le1$.
The actual variance is exactly
\[
        \int_I g(\omega)n_0(\omega)
           [1+f(\omega)/n_0(\omega)]
           |H(\omega)|^2|\widehat s(\omega)|^2d\omega .
\]
Here $n_0=n_\beta+1/2$. Dividing by the nominal
$Q_0(s)$, the change relative to the calibrated
zero-floor variance is at most $C\epsilon$, uniformly
in every nonzero legal command, however faint its band
signal. This is a relative in-band bound, unlike (W.4).
The normalized variances remain in a fixed compact
positive interval. Using the same localized real switches
of Section~\ref{gaussianshots} in the shorter fixed
command interval, the midpoint estimator has integrated risk
$O(m^{-1}+\sqrt{m/N}+\epsilon)$ with $m$ cells.
Take $m\asymp N^{1/3}$.
For testing take $r=C_1\max(N^{-1/2},\epsilon)$ and
degree sufficiently large that localization bias is a
small constant times $r$; the zero-floor construction
permits this with no absolute variance requirement.
Then the calibration bias is less than the first
multiscale threshold margin by choosing $C_1$ large.
The normalized normal-square concentration and
multiscale random menu from Section~\ref{gaussianshots}
apply verbatim with a fixed constant enlargement of
shot counts, giving $O(r^{-2})\le N$ as in (W.2).
For small $m$ or large radius one can use the bounded-prior
trivial bound. The identity filter is admissible,
so the original statistical converses hold, including
on the shorter command interval.

We next construct exact aliases satisfying the stated
physical restrictions, rather than allowing arbitrary
frequency multipliers unconstrained by a causal impulse.
Choose $d>0$ with $3d\le D$ and
$d\omega_1<\pi$. Write $x(\omega)=\cos(d\omega)$,
$x_0=x(\omega_0)>x_1=x(\omega_1)$, and
$Q(x)=(x_0-x)(x-x_1)$, positive on the band interior.
The measure $d\mu=e(\omega)n_0(\omega)d\omega$
is fixed strictly positive. Put
\[
 \bar x=\frac{\int_I x(\omega)Q(x(\omega))d\mu}
                {\int_I Q(x(\omega))d\mu},
 \quad p_\lambda(x)=Q(x)(x-\bar x+\lambda).
\]
This cubic polynomial vanishes at both band endpoints,
and $\int p_0d\mu=0$, $p_0$ is nonzero.
Expand $p_\lambda(x)=\sum_{j=0}^3 c_j(\lambda)T_j(x)$
in Chebyshev polynomials. Its bounded real coefficients
for $|\lambda|\le1$ define the causal measure
$\nu_\lambda=\sum_{j=0}^3 c_j(\lambda)\delta_{jd}$,
and its Fourier transform $P_\lambda$ has real part
exactly $p_\lambda(\cos(d\omega))$.
Thus we use causal taps only, not a symmetric
noncausal transfer and not an imposed real Fourier
multiplier; its imaginary part is retained.

Set $\gamma=1-\epsilon/2$, $b=\kappa\epsilon$ with
fixed $\kappa>0$ small enough that
$b\sup_{|\lambda|\le1}\|\nu_\lambda\|_{\mathrm{TV}}
\le\epsilon/4$, and define
$h_\pm=\gamma\delta_0\pm b\nu_\lambda$.
Both satisfy (L.1) since
$\|h_\pm\|_{\mathrm{TV}}\le\gamma+\epsilon/4<1$
and $\|h_\pm-\delta_0\|_{\mathrm{TV}}\le3\epsilon/4$.
Let $H_\pm=\gamma\pm bP_\lambda$.
For the thermal world use $h_+$, and for the other
world use $h_-$ and
\[
 f(\omega)=n_0(\omega)
    \left(\frac{|H_+(\omega)|^2}{|H_-(\omega)|^2}-1\right)
 =\frac{4\gamma b n_0(\omega) p_\lambda(x(\omega))}
        {|\gamma-bP_\lambda(\omega)|^2} .
                                                               \tag{L.3}
\]
Define $f=0$ outside $I$.
It remains to enforce the exact energy datum, not just
approximate it. For sufficiently small $b$, $\gamma$
near one and $\lambda$ near zero, the real function
\[
 G(b,\gamma,\lambda)=
 \int_I \frac{p_\lambda(x(\omega))}
                {|\gamma-bP_\lambda(\omega)|^2}d\mu
\]
is continuously differentiable: the denominator is
uniformly bounded away from zero and the polynomial
coefficients are smooth. At $(0,1,0)$ it is zero
and its $\lambda$ derivative is $\int Qd\mu>0$.
The implicit function theorem gives
$\lambda=\lambda(b,\gamma)$ with $G=0$ and
$\lambda\to0$ as $\epsilon\to0$.
Consequently $\int e f=0$ exactly.
The endpoints of (L.3) vanish, and both its magnitude
and its Lipschitz constant are $O(\epsilon)$.
The zero extension is globally Lipschitz; for small
$\epsilon$ it meets every fixed positive prior bound
and keeps $n_\beta+f>0$. Since $p_0$ is nonzero and
the denominators stay bounded, $\|f\|_{L^1(e)}\ge c\epsilon$.
The two physical variances match exactly for all commands:
$n_0|H_+|^2=(n_0+f)|H_-|^2$ pointwise in the band.
This is an actual signed stable four-tap response, with
nonzero instantaneous component and fixed maximal delay.
Every realized waveform remains inside the original
duration and satisfies the relative norm constraint.
The filters and the spectrum are fixed before every
seed and trial. Identical Gaussian conditional laws give
identical transcripts for all adaptive protocols and
arbitrary shot counts. The testing error for this
pair is at least $1/2$ and the reconstruction loss at
least half its spectral separation. Together with the
identity lower bound this proves (L.2).
\end{proof}

\paragraph{Even nonnegative normalized delay weights can alias.}
The same lower order $c\epsilon$ holds if (L.1) is
further restricted to probability measures. This matters
when the implementation is an averaging filter rather than
a signed response. Use five taps at $0,d,2d,3d,4d$
with $4d\le D$, keeping $d\omega_1<\pi$.
Set $q_2(x)=(1-x)Q(x)$ and choose $\bar x$ so
$\int q_2(x)(x-\bar x)d\mu=0$.
Use the degree-four polynomial family
\[
 p_\lambda=q_2(x)(x-\bar x)
   +\lambda_0(1-x)+\lambda_1(1-x)x+\lambda_2 q_2(x).
\]
Define $P_\lambda,\nu_\lambda$ by its real Chebyshev
coefficients as before, now through degree four.
Every $p_\lambda(1)=0$, so $\nu_\lambda$ has mass zero.
Choose fixed $K>0$ larger than all absolute coefficients
in a small neighborhood of $\lambda=0$.
With $b=\kappa\epsilon$ use the common probability
response
$h_c=(1-4Kb)\delta_0+Kb\sum_{j=1}^4\delta_{jd}$
and $h_\pm=h_c\pm b\nu_\lambda$.
For sufficiently small $\epsilon$ both are positive
probability measures; their delayed weights are nonnegative,
their instantaneous coefficient is positive, and
choosing $\kappa$ small gives
$\|h_\pm-\delta_0\|_{\rm TV}\le16Kb\le\epsilon$.
Write $H_c$ for the transform of $h_c$,
$E(b,\lambda)=\Re(H_c\overline{P_\lambda})$.
Then $|H_+|^2-|H_-|^2=4bE$.
Use the three exact equations
\[
 E(b,\lambda)(\omega_0)=E(b,\lambda)(\omega_1)=0,
 \qquad
 \int_I E(b,\lambda)|H_c-bP_\lambda|^{-2}d\mu=0.
\]
They hold at $(b,\lambda)=(0,0)$.
The first two rows of the $\lambda$ Jacobian at that
point evaluate $(1-x),(1-x)x,q_2(x)$ at the two
distinct endpoints $x_i<1$. The first two columns
have nonzero determinant, and the third is zero.
The third row evaluates the integrals of those functions
and its third entry is $\int q_2d\mu>0$.
Thus the Jacobian is invertible. The implicit function
theorem enforces all three conditions with $\lambda(b)\to0$.
Defining $f=4bn_0 E/|H_c-bP_\lambda|^2$ on the band
and zero outside gives the same exact alias and
$\|f\|_{L^1(e)}\ge cb$ for small $b$, by the same
nonzero leading polynomial and smoothness argument.
This proves that even positive normalized finite
delay averaging cannot remove the linear precision floor,
although a shared scalar gain alone can, as we show next.

\paragraph{The scalar-gain endpoint of the hierarchy.}
If the only unknown waveform calibration is
$A(s)=a s$ with one positive constant
$a\in[a_-,a_+]$, $0<a_-<a_+<\infty$ fixed,
then the ideal statistical rates $N^{-1/2}$ for testing
and $N^{-1/3}$ for reconstruction hold without a
calibration precision term. This statement allows an
unknown gain even outside the small-error class.
To see this, let $q=a^2$ and $h_0=f/n_0$.
A relative variance under a localized command is
$q(1+\int h_0 d\mu_s)$.
On a grid of $m$ cells, select a random cell with known
probability equal to its mass under the probability
measure proportional to $e n_0d\omega$, and use a
localized command at its midpoint with bias $O(1/m)$.
The energy datum $\int e n_0 h_0=0$ ensures that
the mean of the squared normalized report over this
setting distribution equals $q+O(1/m)$.
All squared reports have uniformly bounded variance
by the compact positive Gaussian variance interval.
With $M$ independent reports their average (clipped to
the gain interval $[a_-^2,a_+^2]$) estimates $q$
in expected absolute error $O(M^{-1/2}+m^{-1})$,
and with any fixed desired confidence by Chebyshev.
For reconstruction reserve a fixed fraction of the
shots for this gain estimate with $m\asymp N^{1/3}$ and
use the rest for the previous midpoint design, divide
by the clipped $q$ estimate. The gain error contributes
at most the same order $N^{-1/3}$.
For testing fix target $r=C N^{-1/2}$, use
$m\ge C'/r$ for both calibration and testing design
and a fixed fraction of the shots for the gain estimate.
Its error is a sufficiently small fraction of $r$
with arbitrarily preassigned constant probability
on choosing the radius constant $C$ large. Conditional
on that event the multiscale test is robust to the
remaining common variance bias, as above; independent
later shots supply the same concentration. The gain
failure event is added to the two decision errors.
The lower bounds restrict to any single gain in the
interval and then recover the earlier ideal converse.

The three distinct resources are therefore a shared
scalar gain (no deterministic precision floor here),
a stable unknown fixed signed causal convolution (a
linear precision floor), and an arbitrary precommitted
norm-relative waveform transformation (the logarithmic
floor of W.2). With known T and D, a polynomial decrease
in convolution uncertainty suffices to recover the ideal
rates, in contrast to the much stronger precision needed
in (W.1). These conclusions do not extend without proof
to arbitrary time-dependent linear maps, general time-dependent kernels, joint positive readout floors,
or a particular laboratory calibration procedure.

\section{A separately prepared matched reference removes the filter floor}
\label{matchedref}
The science-only experiment in Section~\ref{linearcal}
does not have a trusted reference preparation through the instrument.
We now change the acquisition resource: independent zero-floor reference
shots with the exact spectrum $n_0=n_\beta+1/2$ can be interleaved
with science shots, with the same commanded real switch and the same
fixed response. Both shots count towards the budget. Comparing
noise sources through a switched readout has a physical precedent
in Johnson noise thermometry \cite{JNT}; sharing the response is
a substantive condition, not automatic on changing the source.
We do not assume access to the waveform realized after filtering.

Let $\mathcal H$ consist of real signed measures on $[0,D]$
with $\|h\|_{\rm TV}\le B$ and $|H(0)|\ge b_*>0$, where
$H(\omega)=\int e^{i\omega t}dh(t)$. Fix $B\ge1$,
$0<b_*\le1$; in particular all probability delay measures
are included. No closeness to the identity or nonvanishing
transfer over the band is imposed. For a nonzero command
$s\in C_c^\infty((0,T-D);\mathbb R)$, $\|s\|_2\le1$,
write $V_s(f;h)=\int_I gn_0(1+f/n_0)|H|^2|\widehat s|^2$.
With independent centered normals $X,Y$ of respective variances
$V_s(f;h_s),V_s(0;h_r)$, record just the bit
$\mathbb 1_{\{|X|>|Y|\}}$. In the matched case $h_s=h_r$.
Allow other policies (including full real reads) for all converses.

\begin{theorem}[Matched reference and path mismatch]\label{matchthm}
Under the fixed physical prior and exact energy datum of Section 1,
the zero-floor matched-reference experiment with a total hard
budget $N$ has sharp testing radius $\Theta(N^{-1/2})$ and
reconstruction risk $\Theta(N^{-1/3})$, uniformly over
$\mathcal H$, even if the readout is restricted to one paired
comparison bit per two shots.
If the two fixed paths instead satisfy, throughout $I$,
\[
 (1-\epsilon)|H_r|^2\le |H_s|^2\le(1+\epsilon)|H_r|^2,
 \qquad 0\le\epsilon\le\epsilon_0,
 \tag{M.1}
\]
both sharp rates become respectively
$\Theta(\max(N^{-1/2},\epsilon))$ and
$\Theta(\max(N^{-1/3},\epsilon))$.
The positive floor persists even if both paths are probability
measures and the reference response is fixed to the same
measure in the two indistinguishable worlds.
For the weaker absolute impulse condition
$\|h_s-h_r\|_{\rm TV}\le\epsilon$ alone, there is a fixed
integer $K\ge0$ depending only on $D,\omega_1,B,b_*$ such
that sufficient radii are
\[
 O(\max(N^{-1/2},\epsilon^{1/(K+1)})),\quad
 O(\max(N^{-1/3},\epsilon^{1/(K+1)})),
 \tag{M.2}
\]
respectively. The linear-in-$\epsilon$ lower bounds still
apply there; (M.2) is not asserted sharp. If
$|H_r|\ge c_*>0$ throughout $I$, the absolute condition
also gives the sharp linear mismatch term.
\end{theorem}

\begin{proof}
For every legal nonzero switch the variances are positive:
the finite-support Fourier transforms $H$ and $\widehat s$
are nonzero entire functions, whose real zeros are discrete.
Let $q=V_s(f;h_s)/V_s(0;h_r)$, with $s$ here denoting the
same command for both shots. Independent standard normals
have Cauchy ratio, so
\[
 p(q)=\Pr(|X|>|Y|)=\frac{2}{\pi}\arctan\sqrt q.
 \tag{M.3}
\]
In the matched case, $q=1+\int u\,d\mu_{s,h_r}$, where
$u=f/n_0$ and $d\mu_{s,h}=gn_0|H|^2|\widehat s|^2d\omega/
V_s(0;h)$. The ratios lie in a fixed compact subinterval
of $(0,\infty)$: $u$ is uniformly bounded Lipschitz,
and $1+u=(n_\beta+f+1/2)/n_0$ is uniformly positive.
Both $p$ and its inverse on this interval are Lipschitz.
Clipped sample proportions from $m$ independent pairs
therefore estimate $q$ with mean absolute error
$O(m^{-1/2})$ and tail $2e^{-c m t^2}$ at tolerance $t$.
The null bit is exactly fair for every matched path.

\paragraph{Localization at unknown zeros.}
Choose $K$ large enough that
$B\sum_{j>K}(D\omega_1)^j/j!<b_*/2$.
For each real $x\in I$, Taylor expansion from $x$ to zero
has this uniform tail since $|H^{(j)}(x)|\le BD^j$.
Thus at least one of $|H^{(j)}(x)|$, $0\le j\le K$,
is bounded below by a positive fixed constant: otherwise
the finite Taylor sum could not have modulus $b_*/2$.
For a length-$\ell$ interval $J\subset I$, with center
$x_J$, rescale $\omega=x_J+\ell t$, $-1/2\le t\le1/2$.
The polynomial
$\sum_{j=0}^K H^{(j)}(x_J)\ell^j t^j/j!$
has coefficient norm at least $c\ell^K$ for $0<\ell\le1$.
The positive definite monomial Gram matrix on this interval
bounds its $L^2$ norm below by $c'\ell^K$, also for complex
coefficients. The uniform Taylor remainder has $L^2$ norm
$O(\ell^{K+1})$. Therefore uniformly in $h,J$,
\[
 \int_J |H(\omega)|^2d\omega\ge c''\ell^{2K+1}
 \tag{M.4}
\]
for all sufficiently small $\ell$.
Fix any $x$ in the band. Take a continuous amplitude bump
$b_{x,\ell}$ between zero and one, equal to one on an interior
interval of length $\ell$ within $O(\ell)$ of $x$, and
zero outside an $O(\ell)$ neighborhood of $x$. One-sided
neighborhoods are used near endpoints. The real polynomial
construction of Section~\ref{gaussianshots}, with a short
base pulse supported in $(0,T-D)$, gives an unnormalized
real switch $s_0$ whose Fourier magnitude differs from
$b_{x,\ell}$ by at most $c_1\ell^{K+1}$ everywhere on
$I$. Indeed choose a polynomial approximating
$b_{x,\ell}/|\widehat p|$ in the coordinate $\omega^2$.
Then on the core interval the magnitude is at least $1/2$;
the full weighted variance is bounded below by
$c\ell^{2K+1}$ before normalization, while the
out-of-neighborhood contribution is $O(\ell^{2K+2})$.
Consequently, after norm rescaling the command,
\[
 \left|\int u\,d\mu_{s,h}-u(x)\right|\le C\ell
 \tag{M.5}
\]
for every $h\in\mathcal H$ uniformly, and also
$\|\widehat s_0\|_{L^2(I)}\le C\ell^{1/2}$.
The proof does not lower-bound the actual variance after
normalization; in particular it is not a positive-floor result.

\paragraph{Inference and mismatch.}
Under (M.1) the true ratio differs from
$1+\int u\,d\mu_{s,h_r}$ by at most $C\epsilon$ for
every command, and remains in a fixed compact positive interval
when $\epsilon_0$ is small. Thus (M.5) gives bias
$C(\ell+\epsilon)$, also under the unmatched null.
For the absolute condition,
$|H_s-H_r|\le\epsilon$ on the real line. At the
unnormalized localized command, let
$\|v\|_w^2=\int_I gn_0|v|^2$.
Then
\[
 \frac{\|(H_s-H_r)\widehat s_0\|_w}
      {\|H_r\widehat s_0\|_w}
 \le C\epsilon\ell^{-K}.
\]
The difference of squared norms, now with weight
$gn_0(1+u)$ in the numerator, is bounded by Cauchy--Schwarz
and the triangle inequality. Hence the ratio error is
$O(\epsilon\ell^{-K}+\epsilon^2\ell^{-2K})$.
Choose $\ell\ge\epsilon^{1/(K+1)}$ times a fixed
constant and keep $\ell$ small, so this is $O(\ell)$
and the ratios are uniformly positive and bounded.
A uniform pointwise lower bound on $|H_r|$ instead
implies (M.1) with a constant multiple of $\epsilon$.

For reconstruction choose $m\asymp N^{1/3}$ grid
centers, repeat each command $\lfloor N/(2m)\rfloor$
times with fresh independent pairs, and interpolate the
clipped inverse of (M.3) minus one, multiplied by $n_0$.
Use $\ell\asymp m^{-1}$ in the matched and (M.1) cases,
or $\ell\asymp\max(m^{-1},\epsilon^{1/(K+1)})$
in the absolute case. The bias, mesh error and mean
absolute sampling error integrate to
$O(m^{-1}+\sqrt{m/N}+b)$ where $b=0,\epsilon$ or
$\epsilon^{1/(K+1)}$, respectively.
For testing use the multiscale design of
Section~\ref{gaussianshots} with target radius
$r=C_0\max(N^{-1/2},b)$ and localization length a small
constant times $r$ (in the absolute case
$\epsilon\ell^{-K}$ is also a small fraction of $r$
on choosing $C_0$ large). The grid average of the absolute
$q-1$ is at least $cr$ under alternatives of separation $r$,
and under the null every $|q-1|$ is below a small fraction
of the first threshold. More explicitly, the Lipschitz
grid approximation error and bias can be made below
$c_0r/16$, where $\int|u|/|I|\ge c_0r$ for every alternative.
Test at $a_j=2^jc_0r/8$ up to the fixed upper bound;
draw $M_j=\lceil C2^j\rceil$ independent grid points
and take $\lceil C'(1+j+\log M_j)a_j^{-2}\rceil$ pairs
at each. Reject on estimated $|q-1|\ge a_j/2$.
The null errors sum to an arbitrarily small fixed
constant by the Bernoulli tails; a true exceedance
$|q-1|\ge a_j$ triggers with probability at least $3/4$.
The dyadic tail inequality gives
$\sum_j a_j\Pr(|q-1|\ge a_j)\ge c'r$, hence the
miss probability is exponentially small in $C$.
The total hard cap, counting two shots per pair,
is $O(r^{-2})$, since $\sum_j(1+j)2^{-j}<\infty$.

For the statistical lower bounds restrict to the identity
response on both paths. All reference shots are then
conditionally known Gaussian draws independent of $f$,
which a science-only protocol can simulate using private
randomness without consuming a science shot.
The exact-energy testing and cube reconstruction
converses of Section~\ref{gaussianshots} therefore apply
with at most $N$ actual science shots, even for adaptive
stopping and access to full real outcomes.
For the deterministic mismatch lower bound use the
positive five-tap construction in Section~\ref{linearcal}
with parameter $c\epsilon$ for a sufficiently small
constant $c$. In both worlds fix the reference path to
$h_+$ and its spectrum to $n_0$. In the thermal world
the science path is also $h_+$; in the nonthermal world
it is $h_-$ with the exact energy-matched occupation
constructed there. Then all reference laws coincide
and all science laws coincide pointwise for every command.
The two responses obey both mismatch bounds with tolerance
$\epsilon$, because $|H_+|$ is bounded away from zero
uniformly and $\|h_+-h_-\|_{\rm TV}=O(c\epsilon)$.
Both are probability measures and the separation is
at least $c'\epsilon$. The two-world transcript argument
proves the claimed lower bounds and completes the proof.
\end{proof}

The matched-source result is a relative observation
interface rather than an inversion of $h$. Actual
interleaved preparations of a trusted reference are an
extra physical resource. Even an exactly shared known
positive detector floor does not in general restore the
ideal rates: specialize to the identity-filter subclass,
simulate all independent reference shots, and apply the
positive-floor converse of Section~\ref{gaussianshots}.
Uncontrolled source-dependent drift, correlations between
the two preparations, and finite-precision comparisons of
arbitrarily faint samples are not covered. For absolute
path mismatch near transmission zeros, the optimal
tolerance exponent remains open.

\section{Absolute path mismatch: notch order, rather than worst local amplitude}
The complete-data ambiguity for absolute impulse errors is not in general linear. We improve the sufficient power in (M.2) by using the global Lipschitz prior, and demonstrate its sharpness for a hierarchy of concrete causal probability filters. In this section all real reference and science Gaussian reports are available (not just the sign of the paired comparison). There is no positive detector floor or lower command-amplitude limit.

\begin{theorem}[Integrated notch bound]\label{notch}
In the fixed zero-floor experiment of Theorem~\ref{matchthm}, suppose the allowed reference paths satisfy
\[
 |\{\omega\in I:|H_r(\omega)|\le a\}|\le C a^{1/k}\quad(0<a<a_0),
\]
for some fixed integer $k\ge1$. For absolute impulse mismatch at most $\epsilon$ the testing radius and reconstruction risk are bounded by
\[
 C\max\{N^{-1/2},b_k(\epsilon)\},\qquad
 C\max\{N^{-1/3},b_k(\epsilon)\},
\]
where $b_1(\epsilon)=\epsilon\log(e/\epsilon)$, $b_k(\epsilon)=\epsilon^{2/(k+1)}$ for $k>1$, and $b_k(0)=0$. The full bounded-delay class of Theorem~\ref{matchthm} satisfies the assumed bound with some fixed $k$ (or one can use the linear law if uniformly bounded away from zero). For every even $k\ge2$ there exist a fixed band, fixed delay room and a family of nonnegative normalized finite-tap reference paths satisfying the assumed bound with $k$ for which both displayed orders are sharp. The lower bound holds for all adaptive randomized protocols, even with unlimited shots for the mismatch term, and even if the reference impulse itself is disclosed.
\end{theorem}

\paragraph{Analytic uniformity.}
Use the Taylor derivative lower bound in Section 11. At every real point a derivative of order at most the fixed $K$ of either the real or imaginary part has absolute value at least a uniform positive constant. A uniform bound on the next derivative gives the same lower bound, halved, on a fixed-radius neighborhood. A finite subdivision with this radius and the one-dimensional derivative sublevel estimate \cite{CCW} gives measure $O(a^{1/K})$ (a zeroth-order lower bound contributes nothing for small $a$). The sublevel sets also have a uniformly bounded number of components, regardless of their measure. Indeed the entire function $H_r(z)H_r(-z)-a^2$ equals $|H_r|^2-a^2$ on the real line, has modulus at least $b_*^2/2$ at zero for small $a$, and is bounded by $B^2\exp(4D\omega_1)+a^2$ on $|z|=2\omega_1$. Jensen's formula bounds its number of zeros on $|z|\le\omega_1$ uniformly (take a slightly larger inner disk if needed). This also proves a uniform $O(1/m)$ discrepancy for the fraction of a regular midpoint grid lying in any such sublevel set. These statements do not require the locations of the zeros to be known.

\paragraph{Discarding an uncertain set.}
It is useful first to give an elementary missing-domain inequality. If $v$ is uniformly Lipschitz, $E\subset I$ has measure $s\le |I|/4$, then
\[
 \int_I |v|\le 2\int_{I\setminus E}|v|+2\operatorname{Lip}(v)s^2.
 \tag{Z.1}
\]
For each $x\in E$, its interval of radius $2s$ intersected with $I$ contains at least $s$ of good measure. Average the Lipschitz inequality there, then integrate over $E$; the multiplicity of $x$ in that average is at most $s$. The analogous bound on an equally spaced grid follows with $s$ replaced by $(\#E+1)|I|/m$, since a neighboring block of at most $2\#E+2$ indices contains at least $\#E$ good indices. The case of no discarded indices needs no bound.

Write $R(x)=|H_r(x)|^2$, $S(x)=(1+u(x))|H_s(x)|^2$, $u=f/n_0$. Set $\tau=\epsilon^{k/(k+1)}$ when $\epsilon>0$. On points with $|H_r|\ge c\tau$ the ideal relative observation $S/R-1$ differs from $u$ by at most $C\epsilon/|H_r|$ and remains in a compact variance-ratio interval. The discarded low-amplitude set has measure $O(\tau^{1/k})$, so the cost of the discarded set in (Z.1) is $O(\tau^{2/k})$. The integrated discrepancy on accepted points is controlled by
\[
 \epsilon\int_I\frac{dx}{\max(\tau,|H_r(x)|)}
 \le C\begin{cases}
 \epsilon\log(e/\tau),&k=1,\\
 \epsilon\tau^{1/k-1},&k>1.
 \end{cases}\tag{Z.2}
\]
This follows by integrating the sublevel bound over dyadic amplitude bands. The same estimate holds for midpoint averages up to an additional $O(\epsilon/(m\tau))=O(1/m)$, by the component bound and summation of the geometric grid errors. Both the integrated discrepancy and the squared discarded length are therefore $O(b_k(\epsilon))$.

\paragraph{Real commands and an unobserved nuisance path.}
At any requested frequency $x$, and any prespecified positive tolerance $\zeta$, construct one legal nonzero real switch whose science and reference variances divided by the known nominal variance $A_x=\int_I gn_0|\widehat s|^2$ differ respectively from $S(x),R(x)$ by at most $\zeta$. To do so use the amplitude-bump approximation by finite real translated pulses in Section 7, with support in a sufficiently small neighborhood of $x$ and sufficiently small leakage; divide the actual variances by the known $A_x$. The uniform Lipschitz bounds for $S,R$, positivity of the nominal density and arbitrarily accurate polynomial approximation suffice. This normalization is classical postprocessing; the command is still normalized to respect the original switch cap. Neither the absolute realized variance nor the reference impulse is assumed known. For target resolution $r$, choose $\zeta\le c r\tau^2$ (with the constant sufficiently small). No charge in the stated shot model depends on how small $A_x$ is. Estimate the normalized reference variance by a pilot batch of independent normal squares, obtaining $\widehat R$ within a factor two of its actual value with probability at least $1-2e^{-c q}$ for $q$ pilot shots. Accept only if $\widehat R\ge 2\tau^2$. On this good pilot event all accepted positions have $|H_r|\ge c\tau$, and all positions with $|H_r|\ge 3\tau$ are accepted. On accepted points the actual variance ratio minus one, denoted $v_x$, satisfies
\[
 |v_x-u(x)|\le B_x:=C(\epsilon/\sqrt{\widehat R}+c r),
\]
with $C$ chosen from the uniform prior and the numerical constants, and with $\int B_x$ over accepted positions bounded by (Z.2) plus $O(c r)$. The bounds apply pointwise on every good pilot event, even though the acceptance and $B_x$ are random. The ratio stays in a fixed compact positive interval, so independent fresh paired comparison bits estimate $v_x$ with expected error $O(q^{-1/2})$ and tails $2e^{-c' q t^2}$ as in (M.3). Using real pilot values is essential to this argument; it does not prove the bit-only version of the absolute-mismatch improvement.

\paragraph{Testing.}
For clarity here is the hard-budget construction avoiding a grid of pilots. Take independent uniform continuous frequencies at dyadic levels with thresholds $a_j=2^j c_0r$, up to the fixed uniform upper bound, and $M_j=\lceil C_1 2^j\rceil$ frequencies at each level. At each frequency spend $C_2(1+j+\log M_j)$ pilot shots; use independent fresh pairs only on accepted frequencies, with $C_3(1+j+\log M_j)a_j^{-2}$ pairs. Reject if $|\widehat v_x|>B_x+a_j/2$. The pilot and sampling failure probabilities under the null sum to an arbitrarily small constant; under the null $|v_x|\le B_x$. On the deterministic strong set $|H_r|\ge3\tau$, all good pilots accept and $B_x\le C'(\epsilon/|H_r|+cr)$. By (Z.1) and (Z.2), if the separation is at least a sufficiently large constant times $r\ge b_k(\epsilon)$, then
\[
 \int_I 1_{|H_r|\ge3\tau}
       (|u|-2C'(\epsilon/|H_r|+cr))_+\,dx\ge c_4 r .
\]
Thus dyadic layer summation gives $\sum_j a_j\Pr(W\ge a_j)\ge c_5r$ for the integrand $W$ above, choosing $c_0$ small. A good pilot and a sampling error at most $a_j/2$ reject at every such exceedance (use strict margins, or replace the threshold by $a_j/3$). Independence across requested frequencies makes the miss probability arbitrarily small by choosing $C_1$ large. Counting the pilot shots as well as all science and reference pair shots, the worst cost is $O(r^{-2}\sum_j(1+j)2^{-j})+O(r^{-1}\log(e/r))=O(r^{-2})$. This establishes the first upper order without a high-confidence pilot for an infinite grid.

\paragraph{Reconstruction.}
Use $m\asymp N^{1/3}$ regular midpoints, $r=1/m$, $O(\log m)$ pilot shots per point with total failure probability $O(1/m)$, and $\asymp N/m$ fresh counted pair shots per accepted point. Fit a legal occupation with normalized absolute-error objective on the accepted grid within $m^{-1}$ of its infimum. Such an approximate fit exists by definition and the strict positivity constraint need not define a compact class. The true occupation is a feasible competitor, so the fitted difference on the accepted grid has expected normalized sum $O(m^{-1}+\sqrt{m/N}+b_k(\epsilon))$. On the event that all pilots are good, the unaccepted grid fraction is $O(\tau^{1/k}+1/m)$ and the discrete (Z.1) applies to the uniformly Lipschitz fit difference. Off this event use bounded loss. Interpolate with the Lipschitz class, introducing $O(m^{-1})$ additional error. For sufficiently small $\epsilon$ and large $m$ the discarded fraction meets (Z.1); other values use a bounded trivial loss with changed constants. This proves the reconstruction bound. At $\epsilon=0$ use Theorem~\ref{matchthm} directly.

\paragraph{Matched family of actual positive-delay filters.}
Fix any even $k\ge2$, $I=[2,3]$ in fixed frequency units, a tap delay one in reciprocal units, and maximum delay $D\ge4k$ with $T>D$. Let $x=\cos\omega$, choose distinct $c_1,c_2$ in the interior of $[\cos3,\cos2]\subset(-1,0)$, and put
\[
 P_t(x)=((x-c_1)^k+t^k)((x-c_2)^k+t^k),\quad
 H_r(\omega)=e^{2ki\omega}P_t(x)/P_t(1).
\]
The Laurent coefficients before shifting are strictly positive at every power between $-2k$ and $2k$ (both negative centers give strictly positive monomial coefficients, and cosine powers have nonnegative Laurent coefficients). Thus $H_r$ is a real causal probability measure on $0,1,\ldots,4k$, uniformly strictly positive in each coefficient for small $t\ge0$. In particular $B=b_*=1$ is allowed. The sublevel bound is uniform in $t$: near each separated center, $P_t$ is bounded below by $c(|x-c_i|^k+t^k)$; off both it is bounded below by a positive constant. The cosine change of variable and its inverse are uniformly Lipschitz here.

Let $a=\cos3,b=\cos2$ and set $Q(x)=(1-x)(x-a)(b-x)$. Let $L_i$ be the two linear Lagrange polynomials satisfying $L_i(c_j)=\delta_{ij}$, and define $p_\lambda=Q(x)(L_1(x)-\lambda L_2(x))$. It has degree at most four, vanishes at the frequency endpoints and at $x=1$, and its values at the centers have opposite signs for positive $\lambda$. For the thermal world use the reference impulse also as science impulse. In the alternative use
\[
 H_s=e^{2ki\omega}(P_t+t^{k+1}\gamma p_\lambda)/P_t(1),\qquad
 f=n_0\left[\frac{P_t^2}{(P_t+\gamma t^{k+1}p_\lambda)^2}-1\right]
 \tag{Z.3}
\]
inside the band and zero outside. A fixed small $\gamma>0$ and bounded $\lambda$ preserve strict positivity of every probability tap and normalization (degree $4\le2k$, and $p_\lambda(1)=0$). They give impulse TV discrepancy $O(\gamma t^{k+1})$. The exact spectral identity $(1+f/n_0)|H_s|^2=|H_r|^2$ is immediate.

Here $p_\lambda/P_t=O(t^{-k})$ and its $x$ derivative is $O(t^{-k-1})$ uniformly: near one center differentiate the single small factor, whose logarithmic derivative is $O(t^{-1})$, and the other factor is bounded away from zero. Hence $f=O(\gamma t)$ with Lipschitz bound $O(\gamma)$, continuously zero at the endpoints, so all fixed prior bounds and strict occupation positivity hold for small enough $\gamma,t$.

For the energy constraint, let $d\mu=e n_0d\omega$ and denote by $w(x)>0$ its continuous density in the cosine variable. As $t\downarrow0$, uniformly for bounded $\lambda$,
\[
 t^{-2}\int_I e f\,d\omega
 \longrightarrow -2\gamma C_k\bigl(A_1-\lambda A_2\bigr),
 \quad C_k=\int_\R\frac{dy}{1+y^k},
 \quad A_i=\frac{w(c_i)Q(c_i)}{|c_1-c_2|^k}>0.
\]
Indeed expand $(1+z)^{-2}-1=-2z+O(z^2)$, where $z=\gamma t^{k+1}p_\lambda/P_t$ has sup norm $O(t)$ and integral magnitude $O(t^2)$ by rescaling $x=c_i+ty$ at both centers. The scaled integral converges dominatedly using $(1+y^k)^{-1}$, integrable for $k>1$; contributions away from the centers are $O(t^{k+1})=o(t^2)$. Take $\lambda$ in the fixed compact interval $[A_1/(2A_2),2A_1/A_2]$. The two endpoint energy signs are strict for small $t$, so continuity produces an exactly energy-matched $\lambda_t$ in this interval. Over $|x-c_1|\le t$ the ratio in (Z.3) differs from one by at least $c\gamma t$, uniformly in that interval of $\lambda$; hence $\int e|f|\ge c\gamma t^2$. Choose $t=c'\epsilon^{1/(k+1)}$ with the fixed $c'$ small enough for the TV budget. Both conditional Gaussian laws, reference and science, agree exactly in the two worlds for every possible physical command. This proves the alias lower bound including adaptive randomized policies and full real observations. The reference itself is identical in both worlds. The identity reference may be added to this family without impairing the sublevel bound; then the ideal statistical lower bounds of Theorem~\ref{matchthm} also apply, giving the stated sharp combined orders for that class.

These constructions show that transmission notches can produce a genuinely nonlinear calibration barrier even for positive normalized fixed finite-tap averaging and an independently trusted reference. The exponent describes the order of an allowed notch family, not the unknown optimal exponent for every bounded-delay class or every fixed band and delay budget. The $k=1$ logarithmic sufficient term is not claimed matching. The distinction from classical derivative sublevel estimates is the physical energy-matched alias and hard-shot global inference with an unobserved path. No extrapolation to positive detector floor or finite numerical readout precision is made.

\section{What a fixed-duration null can certify}
A deterministic sweep buys inverse-linear resolution until the logarithmic noise floor dominates. A pre-existing alternative can instead be tested at that floor by a single continuously randomized real switch, or by two reference-equalized switches under shared affine calibration. This changes the count of settings for decision, not general recovery or the physical noise floor. Adaptive randomized reconstruction has the same sharp count--precision order as deterministic reconstruction, even allowing arbitrary linear probes in its count converse. The fixed alternative before the seed and bounded per-reading absolute errors are essential model assumptions; continuous randomization is only necessary for the exact-data version of this construction; the randomization confidence is not a stochastic shot-count guarantee. Below that floor, even complete data from admissible switches are consistent with both a thermal occupation and a positive nonthermal occupation of the same energy. For Gaussian samples, the uniform crossover in Theorem~\ref{crossthm} quantifies the additional absolute signal-strength resource: polynomial improvement in a positive floor is insufficient to restore either ideal zero-floor shot rate. With unmeasured norm-relative waveform error, Theorem~\ref{waveformthm} instead gives exact global aliases at a fixed positive error even at zero readout floor. The sharper distinction for actual linear time-invariant calibration is the linear floor of Theorem~\ref{linthm}; an unknown scalar gain alone has no such floor with the energy datum. A separately prepared matched reference removes the science-only calibration floor exactly at zero detector floor; it does not circumvent the positive detector-floor bound or source-path mismatch. Theorem~\ref{notch} gives the improved absolute-mismatch law and exact nonlinear aliases for positive probability paths. The matching design concerns bounded-frequency occupations in this specific linear fluctuation model; it does not distinguish non-Gaussian states sharing all two-point spectra, certify a general KMS state, determine hardware shot counts beyond the declared Gaussian variance model, or give uniform estimates as \(T\), the band, or the smoothness budget varies.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}